\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=26mm,headheight=22pt,headsep=15pt,footskip=20pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage{amsmath,amssymb,amsthm}
\newcommand{\volmaintitle}{Hilbert’s twentieth problem on variational integrals}
\newcommand{\volsubtitle}{A proposed solution by generalized minimization}
\newcommand{\volfulltitle}{\volmaintitle. \volsubtitle}
\newcommand{\coverface}{\normalfont\fontencoding{OT1}\fontfamily{cmss}\mdseries\fontsize{20.74}{25}\selectfont}
\newcommand{\paperheading}{\normalfont\fontencoding{OT1}\fontfamily{cmr}\fontseries{bx}\selectfont\color{ink}}
\usepackage{microtype,xcolor,booktabs,enumitem,titlesec,fancyhdr,needspace,xurl,graphicx}
\microtypesetup{expansion=false}
\definecolor{ink}{HTML}{183653}
\definecolor{bodytext}{HTML}{172432}
\definecolor{accent}{HTML}{006B61}
\definecolor{soft}{HTML}{36536A}
\definecolor{rulegray}{HTML}{B5C9CD}
\definecolor{pane}{HTML}{F1F6F7}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,bookmarksopen=true,bookmarksopenlevel=0,hypertexnames=false,pdfauthor={Adam Henriksson}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{start}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{accent}\thepage}\renewcommand{\headrule}{}}
\newenvironment{synopsis}{\begingroup\fontsize{10.6}{13.7}\selectfont\noindent}{\par\endgroup\vspace{3pt}}
\newcommand{\keywords}[1]{}
\newcommand{\file}[1]{{\small\nolinkurl{#1}}}
\newtheoremstyle{result}{7pt}{6pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}

\titleformat{\section}{\normalfont\sffamily\bfseries\large\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing{\section}{0pt}{14pt plus 2pt minus 1pt}{7pt}
\titlespacing{\subsection}{0pt}{7pt plus 1pt}{.45em}
\setlist{leftmargin=1.75em,topsep=3pt,itemsep=2pt,parsep=1pt}
\newcommand{\noteend}{\par\medskip\needspace{3\baselineskip}\noindent{\color{ink}\bfseries Use of AI tools.} The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.\par}
\newcommand{\R}{\mathbb R}

\AtBeginDocument{\lefthyphenmin=2\relax\righthyphenmin=3\relax\hyphenation{arXiv}}

\hypersetup{filecolor=accent,pdfdisplaydoctitle=true}
\renewcommand{\file}[1]{\mbox{\small\nolinkurl{#1}}}
\newcommand{\companion}[2]{\href{https://zenodo.org/records/25989328/files/Hilbert-XX-Complete.pdf\#page=#1}{#2}}
\newcommand{\voltitle}[1]{\par\noindent{\paperheading\fontsize{17.28}{21}\selectfont\raggedright #1\par}\nobreak\vspace{7pt}}
\newcommand{\volsub}[1]{\par\addvspace{9pt}\noindent{\paperheading\fontsize{14.4}{18}\selectfont\raggedright #1\par}\nobreak\vspace{4pt}\noindent\ignorespaces}
\hypersetup{pdftitle={\volfulltitle},pdfsubject={Sequential minimization, first variations and the boundary data},pdfauthor={Adam Henriksson},bookmarksdepth=2}
\newcommand{\Om}{\Omega}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\nn}[1]{\lVert#1\rVert}
\newcommand{\paperpart}[3]{\clearpage\phantomsection\label{#1}\pdfbookmark[0]{#2. #3}{short-#1}%
\fancyhead[L]{\sffamily\small\color{accent}\thepage\quad\hyperref[first]{Introduction}\quad\hyperref[guide]{Results and proofs}}%
\fancyhead[R]{\sffamily\small\color{ink}Hilbert’s twentieth problem on variational integrals}%
\voltitle{#2\quad #3}\noindent\ignorespaces}
\newcommand{\route}[2]{\hyperref[#1]{#2}}
\newcommand{\refpage}[1]{\hyperref[#1]{page~\pageref*{#1}}}
\newcommand{\stephead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace\ignorespaces}
\begin{document}
\color{bodytext}
\thispagestyle{start}\phantomsection\label{first}
\pdfbookmark[0]{\volfulltitle}{start-paper}
\begingroup\centering
{\coverface\color{ink}%
\vphantom{Hj}\smash{\makebox[\linewidth][c]{\scalebox{.935}[1.10]{\fontseries{bx}\selectfont Hilbert's twentieth problem on variational integrals}}}\\%
\volsubtitle\par}
\vspace{10pt}
{\Large\fontencoding{OT1}\fontfamily{lmr}\fontseries{m}\fontshape{n}\selectfont\color{ink}Adam Henriksson\par}
\vspace{3pt}
{\normalsize\fontencoding{OT1}\fontfamily{lmr}\fontseries{m}\fontshape{n}\selectfont\color{accent}Revised January 5, 2027\par}
\vspace{10pt}
{\bfseries\color{ink}Abstract\par}
\endgroup\smallskip
\begin{synopsis}
Consider a finite-order integral with a $C^2$ density on a bounded smooth domain. The fields are smooth in the interior, have finite action and satisfy boundary relations. Assume their class is nonempty and stable under interior variations. A finite generalized minimum exists precisely when the integral is bounded below. Every sequence representing the selected minimum has vanishing interior first variations and recovers the data at positive depths tending to zero.

For prescribed values we characterize ordinary attainment under convexity in the gradient. A limiting field can lose a prescribed normal derivative. On the disk we compute the cost of retaining the derivative law as the energy tends to zero. On an annulus one height bound holds for every minimal graph along a path from zero data to smooth data admitting no solution.

\smallskip
\noindent The computer-assisted proof is partly formalized in Lean. \route{verified}{Section~12} describes the scope of the formal proofs. The \route{p2m}{appendix} links to the ten Prove2Me records.
\end{synopsis}

\par\smallskip{\color{rulegray}\hrule height .4pt}\vspace{10pt}
\voltitle{An example on the disk}
\noindent Let $D$ be the unit disk and $N$ its outer unit normal. Consider
\[
  I(u)=\tfrac12\int_D |Du|^2\,dx,\qquad
  \partial_N u+u=2x_1\quad\text{on }\partial D .
\]
The harmonic solution $u=x_1$ has energy $\pi/2$. For the difference $w$ of two harmonic solutions Green's formula gives $\int_D |Dw|^2+\int_{\partial D}w^2=0$, so this is the only one. Adding $\int_{\partial D}(u^2/2-2x_1u)\,d\sigma$ to $I$ gives the usual Robin functional. Its excess at $x_1+w$ is $\tfrac12\int_D|Dw|^2+\tfrac12\int_{\partial D}w^2$, so $x_1$ minimizes it.

What if we minimize $I$ itself among smooth fields satisfying the same boundary condition? For $j=1,2,\ldots$ put
\[
             v_j(x)=\frac{(|x|^{2j}-1)x_1}{j}.
\]
On the circle $v_j=0$ and $\partial_N v_j=2x_1$. Direct integration gives $I(v_j)=\pi/(2j+1)$. The infimum is zero. No constant satisfies the law, so no field attains it. The sequence tends uniformly to zero, and its first variations tend to zero by Cauchy--Schwarz. Yet the limit has normal derivative zero, whereas $\partial_N v_j=2x_1$ for every $j$.

In \href{https://www.mat.uc.pt/~delfos/hilbertprob.pdf\#page=22}{Problem XX} Hilbert allows an extension of the notion of solution. How much of the law can a minimizing sequence retain? Observations just inside the boundary \route{records}{recover the data}. A small interior perturbation \route{selection}{reduces the first variation}. We show why \route{comparison}{both conclusions hold for every representative} and return to the disk on \refpage{cost}.

\par\smallskip
\noindent{\color{rulegray}\hrule height .4pt}\par
\smallskip
\begingroup\sffamily\small
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}r@{\hspace{1.8em}}lr@{}}
\route{setting}{Definition and theorem}&\pageref{setting}&\route{cost}{Recovery on the disk}&\pageref{cost}--\pageref{profile}\\[3pt]
\route{records}{Proof of the criterion}&\pageref{records}--\pageref{comparison}&\route{annulus}{A height bound on an annulus}&\pageref{annulus}\\[3pt]
\route{scale}{Growing tests and descent}&\pageref{scale}&\route{stronger}{Other notions of solution}&\pageref{stronger}--\pageref{ordinary}\\[3pt]
\route{imposed}{Derivatives and admissible data}&\pageref{imposed}--\pageref{data}&\route{direct}{Prescribed values}&\pageref{direct}--\pageref{stronglimit}\\[3pt]
\route{natural}{Boundary equations}&\pageref{natural}--\pageref{nonlinear}&\route{area}{Area and curvature}&\pageref{area}--\pageref{curvature}\\[3pt]
\route{guide}{Results and proofs}&\pageref{guide}&\route{verified}{Scope of verification} and \route{p2m}{appendix}&\pageref{verified}--\pageref{p2m}
\end{tabular*}
\endgroup

\paperpart{setting}{1}{A generalized minimum}
Let $\Om\subset\R^n$ be a nonempty bounded smooth domain and let $Y_u=j^k u=(Y_0,\ldots,Y_k)$ denote the list of the values of $u:\Om\to\R^q$ and its derivatives up to order $k\ge1$. Write $E$ for the finite-dimensional space of these lists, with a fixed norm. Put
\[
     J(u)=\int_\Om F(x,Y_u(x))\,dx,\qquad m=\inf_{u\in\A}J(u).
\]
Assume that $F\in C^2(\Om\times E)$. The fields in $\A$ are smooth in $\Om$ and $F(\cdot,Y_u)\in L^1(\Om)$ for each of them. Assume that $\A$ is nonempty and $u+\phi\in\A$ for $u\in\A$ and $\phi\in\D(\Om)=C_c^\infty(\Om,\R^q)$.

\volsub{The boundary}
Take the exterior unit normal $N$ and fix a collar $C(y,r)=y-rN(y)$ of width $h>0$. On each of at most countably many nonempty compact boundary sets $S$ take continuous maps $L:S\times E\to\R^b$ and $g:S\to\R^b$. Require, for every $u\in\A$,
\begin{equation}\label{law}
 \lim_{r\downarrow0}\sup_{y\in S}\big|L(y,Y_u(C(y,r)))-g(y)\big|=0 .
\end{equation}
For example, $L(y,Y)=Y_0$ prescribes a value. The choice $L(y,Y)=Y_1 N(y)+Y_0$ prescribes the Robin relation on \refpage{first}. An implicit relation can be imposed by taking $g=0$. On an open arc use a countable exhaustion by compact subarcs. Conditions at the endpoints must be imposed separately. The rate in \eqref{law} can depend on the field, so the limits as $j\to\infty$ and $r\downarrow0$ need not commute.

\volsub{The equation}
For open $V\Subset\Om$, meaning that $\overline V$ is compact in $\Om$, extend tests by zero and put $d(\phi)=\nn{Y_\phi}_\infty$,
\[
 T_u(\phi)=\int_\Om F_Y(x,Y_u)\cdot Y_\phi\,dx,\qquad
 s_V(u)=\sup_{\phi\in\D(V),\ d(\phi)\le1}|T_u(\phi)|.
\]
Here $s_V$ measures the size of the first variation $T_u$ on $V$. For $k=1$, $T_u=0$ gives $\operatorname{div}F_p=F_z$ in distributions. The compact support of the tests leaves the boundary term undetermined.

\volsub{The minimum}
We use two compact metric spaces. The point $e(u)\in Z$ records the graph and distribution of the jet. The point $i(u)\in K$ records these and further observations of the boundary and the action. Forgetting the extra observations gives $\pi:K\to Z$ (\refpage{comparison}). For $(M,b)=(Z,e)$ or $(K,i)$ a sequence represents $P\in M$ if $b(u_j)\to P$. Put
\[
            J_M(P)=\inf_{b(u_j)\to P}\liminf_j J(u_j).
\]
A \emph{generalized solution} is a point of finite minimum value of $J_K$ which recovers \eqref{law} as on \refpage{records} and for which \emph{every} representative satisfies $J(u_j)\to m$ and $s_V(u_j)\to0$ for every $V\Subset\Om$.

\stephead{Theorem}A generalized solution exists if and only if $m>-\infty$. The relaxed action on $K$ agrees with $J$ at ordinary fields. If $m$ is finite, each minimizing $z\in Z$ admits a generalized solution $P$ with $\pi(P)=z$.

\smallskip\noindent Thus we may fix the geometric limit of a minimizing sequence before arranging stationarity. \route{imposed}{Section~6} and \route{data}{Section~6.1} show how to find an admissible field.

\paperpart{records}{2}{Recovering the boundary data}
We first construct $Z$ without using $F$. Apply $\sigma(t)=t/(1+|t|)$ in each coordinate, and take the maximum norm on the resulting cube. Record
\[
 G_u=\overline{\{(x,\sigma Y_u(x)):x\in\Om\}},\qquad
 \mu_u=(x,\sigma Y_u(x))_\#(dx|_\Om).
\]
The graph records exceptional values. The measure records how much volume is carried by each part of the graph. Use Hausdorff distance on compact sets and weak convergence of measures. The sets lie in a fixed compact space and the measures have fixed mass. Both ranges therefore have compact metrizable closures. Put $e(u)=(G_u,\mu_u)$ and $Z=\overline{e(\A)}$. The graph over each interior point of an ordinary field is a singleton, so $e$ is injective.

\volsub{Reading a relation from positive depths}
For one condition \eqref{law} write
\[
 \begin{aligned}
 Q_u(y,r)&=\sigma L(y,Y_u(C(y,r))),\\
 \omega_u(r)&=\sup_{y\in S,\;0<s,t\le r}|Q_u(y,s)-Q_u(y,t)|,\\
 \lambda_u(r)&=\min\{1,r/h+\omega_u(r)\}.
 \end{aligned}
\]
The oscillation bounds the error of a reading at depth $r$. We use it to choose a scale for each field. In the Hausdorff metric record the closed set
\[
 \Gamma_u=\overline{\{(y,r,\lambda_u(r),(1-\lambda_u(r))Q_u(y,r)):
                              y\in S,\ 0<r\le h\}}.
\]
Only interior values occur in the formula. Neither $g$ nor an assigned boundary value is inserted in the observation.

By \eqref{law}, $Q_u$ extends continuously to $r=0$ with value $\sigma g$. Writing $s=r\alpha$, $t=r\beta$, we may maximize over $S\times[0,1]^2$. Uniform continuity then gives continuity of $\omega_u$ down to zero. Consequently $\lambda_u$ runs from zero to one. Each point $(y,r,t,z)$ of the set satisfies
\begin{equation}\label{read}
           0\le r\le ht,\qquad |z-\sigma g(y)|\le 2t.
\end{equation}
Indeed, for $t<1$ the oscillation is at most $t$, and multiplying by $1-t$ changes the value by at most $t$. At $t=1$ the last coordinate vanishes.

\volsub{Passing to the limit}
Inequalities \eqref{read} are closed. For each fixed $y\in S$ and $0\le t\le1$ choose a point above them in each set of a converging sequence. A subsequence converges, giving a point in the limiting set with those same coordinates. Thus the section at $t=0$ consists exactly of
\[
                     (y,0,0,\sigma g(y)),\qquad y\in S .
\]
By \eqref{read} the sections with $t>0$ determine this section as $t\downarrow0$. In particular two distinct right-hand sides for the same operator cannot give the same record. A positive parameter $t$ in a limiting set may still have physical depth $r=0$.

For each representative $u_j$ we can read all the data at strictly positive depths. Choose $0<r_j<\min(h,1/j)$ decreasing so that the errors in \eqref{law} for the first $j$ laws are at most $1/j$ at depth $r_j$. Such a choice is possible by \eqref{law} for each field separately. The observations need not agree with the trace of an interior limit.

\paperpart{selection}{3}{Selecting a nearly stationary field}
Suppose $m$ is finite. We first work on a fixed open set $V\Subset\Om$. The bound on a jet over $V$ may grow with the field. For $c(b)=\min(1,\max(0,b))$ put
\[
 p_V(u)=\sup_{0\ne\phi\in\D(V)}
           \frac{c(J(u)-J(u+\phi))}{d(\phi)} .
\]
An empty supremum means zero. For $\nn{Y_u}_{L^\infty(V)}\le M$ and $0<d(\phi)\le1$, the mean value theorem bounds the quotient by
\[
              |V|\sup_{x\in\overline V,\ |Y|\le M+1}\nn{F_Y(x,Y)} .
\]
For $d(\phi)>1$ it is at most one. The same compact bound permits differentiation under the integral. Applying the definition to $t\phi$ and $-t\phi$ and letting $t\downarrow0$ gives $|T_u(\phi)|\le p_V(u)d(\phi)$. In particular $s_V\le p_V$. We estimate $p_V$ by passing to a complete space.

\volsub{The selection estimate}
Fix $0<\eps\le1$ and choose $w\in\A$ with $J(w)\le m+\eps^2$. For any $a>0$ we claim that some $v\in w+\D(V)$ satisfies
\begin{equation}\label{select}
 J(v)\le m+2\eps^2,\qquad d(v-w)\le\eps^2/a+\eps,\qquad p_V(v)\le 2a .
\end{equation}
Let $X$ be the uniform closure of $\{Y_{w+\phi}|_V:\phi\in\D(V)\}$ in $C_b(V,E)$. On $X$ put
\[
       B(Y)=\int_V F(x,Y(x))\,dx + \int_{\Om\setminus V}F(x,Y_w(x))\,dx .
\]
$B$ is continuous by uniform convergence on bounded jet sets. On the dense set of actual jets, stability gives $B\ge m$, so the bound holds on $X$. The set $X$ is invariant under addition of test jets supported in $V$.

Use $B$ in the formula for $p_V$ on $X$. The preceding bound still applies. To check continuity on a ball, first restrict to $d(\phi)\le L$. The difference of the two increments at $Y$ and $Z$ is bounded by
\[
 |V|\sup |F_{YY}|\,\nn{Y-Z}_\infty d(\phi).
\]
Here the supremum is over $\overline V$ and the enlarged jet ball. This follows by integrating $F_Y$ along each increment. Clipping is $1$-Lipschitz. After division by $d(\phi)$ the bound is independent of the test. The omitted quotients are at most $1/L$, which proves continuity.

Since $X$ is complete, apply \href{https://doi.org/10.1016/0022-247X(74)90025-0}{Ekeland's variational principle} to $B$ starting at $Y_w|_V$. It supplies $Y\in X$ with $B(Y)\le J(w)$, $\nn{Y-Y_w}_\infty\le\eps^2/a$ on $V$, and
\[
               B(Y)\le B(Z)+a\nn{Z-Y}_\infty\qquad(Z\in X).
\]
Taking $Z=Y+Y_\phi$ gives $p_V(Y)\le a$. Approximate $Y$ by an actual jet in the defining set of $X$. Continuity gives all three inequalities in \eqref{select}. The perturbation vanishes off $V$ and preserves every boundary condition.

\volsub{Why we approximate again}
Ekeland gives a jet in the completion. It need not come from a smooth test. Continuity of $p_V$ lets us return to a smooth competitor using only local bounds on $F_{YY}$, even for arbitrarily fast growth at infinity.

\paperpart{comparison}{4}{Why every representative works}
Take an increasing exhaustion $V_j\Subset\Om$ with $\overline{V_j}\subset V_{j+1}$. Write $d_j(u)=\sup_{V_j}|Y_u|$, $R_j=1+d_j$. To recognize a minimizing sequence by its limit, record the comparison
\[
 q(u)=\sup_{v\in\A}
       \frac{c(J(u)-J(v))}{1+d_1(u-v)/R_1(u)} .
\]
For $m$ finite we have $0\le q(u)\le J(u)-m$. Conversely, for each fixed $v$,
\[
           c(J(u)-J(v))\le(2+d_1(v))q(u).
\]
Thus $q(u_j)\to0$ implies $\limsup J(u_j)\le J(v)$ for all $v$, and hence $J(u_j)\to m$. Only one fixed interior set is needed in this comparison.

\volsub{The refined space}
Let $N_-(u)=\int_\Om \max(0,-F(x,Y_u))\,dx$. Form the closure $K$ of
\[
 i(u)=\big(e(u),(\Gamma_u)_S,\sigma N_-(u),q(u),
             (c(p_{V_j}(u)),c(R_j(u)p_{V_j}(u)))_{j\ge1}\big).
\]
It is compact and metrizable, being closed in a countable product of compact metric spaces. Projection $\pi:K\to Z$ is onto by compactness and density.

On either space, with observation map $b=e$ or $i$, close the set of pairs $(b(u),J(u))$ in the product with $[-\infty,\infty]$. Each fiber has a least value. Its sublevel sets are compact projections, so this value is lower semicontinuous. Approximation of a least pair gives a recovery sequence, and taking a subsequence realizing any lower limit gives the reverse inequality. Thus the least value is $J_M(P)$, attained as a limit along a recovery sequence, and $\min J_M=m$. Projecting the closed set of pairs gives
\[
               J_Z(z)=\min_{\pi(P)=z} J_K(P).
\]
If $m$ is finite, each recovery sequence at a minimum of $K$ has $q(u_j)\to0$. Thus $q=0$ there, forcing energy convergence for every representative.

If $i(u_j)\to i(u)$, graph convergence gives $Y_{u_j}(x)\to Y_u(x)$ in the interior, since the limiting graph has only one value there. Also $N_-(u_j)\to N_-(u)$. Fatou's lemma for the positive parts gives $J(u)\le\liminf J(u_j)$. The constant sequence gives equality for the relaxed value. For a common lower bound $F(x,Y)\ge-b(x)$ with $b\in L^1$, apply Fatou to $F+b$ instead. Then $N_-$ may be omitted and ordinary agreement also holds on $Z$. For general signed densities we assert it only on $K$.

\volsub{Prescribing the geometric minimum}
Suppose $m$ is finite and take a recovery sequence $w_j$ for a minimizing point of $Z$. Pass to a subsequence with $J(w_j)\le m+j^{-2}$. Apply \eqref{select} on $V_j$ with $a=\eps=1/j$. The resulting fields $v_j$ satisfy $d(v_j-w_j)\le2/j$. Uniform continuity of $\sigma$ and of continuous functions on $\overline\Om\times[-1,1]^{\dim E}$ gives the same limits for the graphs and measures. Pass to a subsequence with $i(v_j)\to P$. Then $\pi(P)$ is the prescribed point and $J(v_j)\to m$, so $P$ minimizes $J_K$. For $j\ge l$ we have $p_{V_l}(v_j)\le p_{V_j}(v_j)\le2/j$. Hence the $c(p_{V_l})$ coordinate of $P$ is zero for each $l$.

Now take \emph{any} representative $u_j$ of $P$. The coordinate $q$ forces $J(u_j)\to m$. For $\overline V\subset V_l$, the convergence $c(p_{V_l}(u_j))\to0$ gives $s_V(u_j)\le p_{V_l}(u_j)\to0$. The boundary follows from \eqref{read}.

If $m=-\infty$, even an extension assigning each $u$ a cost at most $J(u)$ cannot have a finite minimum, since it would bound $J$ below. This proves the theorem.\hfill$\square$

\paperpart{scale}{5}{How large may the tests be?}
Convergence on fixed tests need not control tests whose norms grow with the jets. Suppose $m$ is finite. We make a second choice of the slope $a$ in \eqref{select}. Begin with any $w_j$ of excess at most $\eps_j^2$, where $\eps_j\downarrow0$. Take $V=V_j$ and
\[
                         a=\eps_j/R_j(w_j).
\]
Then $R_j(v_j)\le(1+2\eps_j)R_j(w_j)$, so for each $l\le j$,
\[
 R_l(v_j)p_{V_l}(v_j)\le R_j(v_j)p_{V_j}(v_j)
                         \le 2(1+2\eps_j)\eps_j .
\]
Take a cluster point of $i(v_j)$. For every representative $u_j$ of this point, the weighted coordinate gives $R_l(u_j)p_{V_l}(u_j)\to0$ for each fixed $l$. Thus if $\phi_j\in\D(V_l)$ and $d(\phi_j)\le C R_l(u_j)$, then
\[
 \max\{ |T_{u_j}(\phi_j)|,\ c(J(u_j)-J(u_j+\phi_j))\}
       \le C R_l(u_j)p_{V_l}(u_j)\longrightarrow0 .
\]
This proves the weighted estimate for at least one minimum. It may lie over a different geometric minimum from the one prescribed in Section~4.

\volsub{Individually bounded jets}
Suppose $R(u)=1+\nn{Y_u}_\infty<\infty$ for each competitor and $F$ is $C^2$ near $\overline\Om\times E$. The same selection on $\Om$ gives a minimizing sequence with $R(u_j)p_\Om(u_j)\to0$. No common bound on $R(u_j)$ is used.

In the bounded-jet version include $1/R(u)$ and the boundary records in $Z$ itself. Replace $r/h$ by $rR(u)/h$ in $\lambda_u$ and use the full norm in $q$. Retain the local tests and add $c(Rp_\Om)$ in the refinement. A zero value of this coordinate gives the weighted estimate on $\Om$ for every representative. At an ordinary point the reciprocal size gives a common jet bound and dominated convergence gives agreement of the actions.

To prescribe a geometric minimum, consider small perturbations supported in a fixed $V\Subset\Om$. For bounded $R$, uniform continuity on bounded sets controls each of finitely many laws. The product metric controls the remaining tail. If $R\to\infty$, the collar near the boundary misses $V$ and at all larger depths $\lambda_u=1$ eventually. In the untouched collar the change in $\lambda_u$ is at most $(r/h)|\Delta R|$. There the last coordinate vanishes. These two cases prove uniform stability for fixed $V$ by subsequences. For $V_j$ first choose $\eps_j\le1/j$ small enough to change the geometric record by less than $1/j$ under a perturbation of size $2\eps_j$. Then choose $w_j$ far enough along the recovery sequence and apply \eqref{select} with $a=\eps_j$.

\volsub{Why a lower bound is needed}
On $D$ write $Y_u=(u,Du)$ and $W(Y)=\sqrt{1+|Y|^2}$ with the Euclidean norm. Choose a nonzero $0\le\eta\in\D(D)$ and put
\[
 c_0=\frac{1+\int_D W(Y_\eta)\,dx}{\int_D\eta\,dx},\qquad
 F(z,p)=W(z,p)-c_0 z .
\]
The full jet Hessian is positive definite, with least eigenvalue $W^{-3}$. For $t>0$, $W(Y_u+tY_\eta)\le W(Y_u)+t|Y_\eta|$ by the triangle inequality in one extra dimension. Hence $J(u+t\eta)-J(u)\le-t$. Thus $m=-\infty$ even with zero boundary values, and the same test gives $T_u(\eta)\le-1$ for every competitor. The obstruction survives if $Y_u/W(Y_u)$ is replaced in the first variation by any measurable field of norm at most one. Indeed its pairing with $Y_\eta$ is at most $|Y_\eta|$ pointwise. This is the bounded flux argument for prescribed curvature, with the value included in the jet. Compare \href{https://doi.org/10.2140/pjm.1980.88.297}{Giusti}.

\paperpart{imposed}{6}{Prescribing a derivative}
Consider a first-order scalar integral. For fields and densities smooth up to the boundary, if we add $\int_{\partial\Om}G(x,u)\,d\sigma$ to $J$ and leave the trace free, the first variation after integration by parts includes
\[
             \int_{\partial\Om}(F_p\cdot N+G_z)\phi\,d\sigma .
\]
This gives a natural boundary equation. If instead we prescribe the derivative on the competitors, a general test that changes the boundary jet need not be allowed. We first have to find a competitor.

\volsub{A continuous law}
On a smooth bounded plane domain let $\tau$ be a continuous unit tangent. Prescribe
\[
              u_N=H(y,u,u_\tau)
\]
in the sense of \eqref{law}, with $H$ continuous. Let $F$ be $C^2$ near $\overline\Om\times E$. Take either all fields of finite action in the sense of \refpage{setting} or all fields of bounded first jet as on \refpage{scale}, subject to the law. In both cases the criterion reduces to boundedness below. Indeed we can even prescribe the boundary value of a given smooth ambient function $f$.

To see this put $b(y)=H(y,f(y),Df(y)\tau(y))-Df(y)N(y)$. We need a correction of value zero and normal derivative $b$. This is a first jet extension problem of the kind treated by \href{https://doi.org/10.1090/S0002-9947-1934-1501735-3}{Whitney}. Here is the construction. Take a smooth defining function $\rho$ with $\rho_N=1$ on the boundary. Choose smooth ambient $b_j$ approximating $b$ there within $2^{-j}$. Start with $\rho b_0$. For $c_j=b_{j+1}-b_j$ add
\[
                 \chi_j c_j\delta_j\sin(\rho/\delta_j),\qquad j\ge0 .
\]
Take smooth $0\le\chi_j\le1$ equal to one near the boundary and supported in shrinking collars where $|c_j|\le4\cdot2^{-j}$ and $|D\rho|$ is uniformly bounded. Choose $\delta_j>0$ so small that $\delta_j\nn{\chi_jc_j}_{C^1}\le2^{-j}$. The term differentiated on the sine is also $O(2^{-j})$. The sum converges in $C^1$ and is locally finite in the interior. On the boundary its value is zero and its normal derivative telescopes to $b$. Adding it to $f$ leaves the tangential derivative unchanged. This gives an admissible field of bounded first jet and finite action. Interior tests preserve the law.

\volsub{What can be read at a common depth?}
The depths on \refpage{records} can depend on the field. For individually bounded jets and finite $m$, can one find a minimizing sequence for which
\[
 \lim_{\delta\downarrow0}\limsup_{j\to\infty}
 \sup_{y\in S,\ 0<r<\delta}|Q_{u_j}(y,r)-\sigma g(y)|=0\,?
\]
For one law this holds exactly when a single sequence of widths $\delta_l\downarrow0$, $0<\delta_l\le h$, leaves the infimum unchanged on imposing
\[
       \sup_{y\in S,\;0<r<\delta_l}|Q_u(y,r)-\sigma g(y)|\le 2^{1-l}
                  \qquad(1\le l\le n)
\]
for each finite $n$. For sufficiency choose a competitor within $1/n$ of the finite infimum under these $n$ constraints. Conversely choose each width so the upper limit is below $2^{1-l}$. Every finite list of constraints then holds along a tail. \companion{61}{Chapter~2, Theorem~27} proves the simultaneous version with stationarity when the compressed laws are uniformly continuous in the jet, uniformly in $y$.

\paperpart{data}{6.1}{When is the admissible class nonempty?}
A lower bound on $J$ is useful only after we have found a competitor of finite action. We give three constructions on a bounded smooth domain. Each applies to the full class with the indicated data. Adding an interior test leaves the field unchanged near the boundary and changes the action only on a compact set. Thus the stability hypothesis of the \route{setting}{theorem} follows in each case.

\volsub{Continuous values}
Let $k=1$ and prescribe $u=f$ with $f$ continuous on $\partial\Om$. Suppose $F\ge a(x)$ with $a\in L^1(\Om)$ and, for each $M>0$,
\[
      F(x,z,p)\le b_M(x)+C_M |p|\quad (|z|\le M),\qquad b_M\in L^1(\Om).
\]
We construct a bounded lift with integrable gradient. Choose smooth $f_j$ on the boundary with $\nn{f_j-f}_\infty\le2^{-j}$. Choose collar depths $t_j$ so that $0<t_{j+1}<t_j/2$ and
\[
 t_j(1+\nn{f_j}_{C^1}+\nn{f_{j+1}}_{C^1})\le 2^{-j}.
\]
At depth $t_j$ put $u=f_j$. Between consecutive depths interpolate by a rescaled smooth cutoff constant near each end. The integral of the absolute normal derivative over the strip is at most $C\nn{f_{j+1}-f_j}_\infty$. The tangential contribution is at most $C2^{-j}$. Both series converge. A cutoff beyond the first strip extends the lift smoothly into the interior. The uniform trace is $f$ and the growth bounds give finite action. Since $J\ge\int_\Om a$, a generalized solution exists. Compare \href{https://www.numdam.org/item/RSMUP_1957__27__284_0/}{Gagliardo's trace theorem} and \companion{33}{Chapter~2, Section~6.1}.

\volsub{A value and a normal derivative}
For the next two constructions assume $F$ is $C^2$ near $\overline\Om\times E$. For $k=1$ prescribe a scalar Lipschitz value $f$ and a continuous outer normal derivative $b$. Smooth the data at scale $s$ in boundary charts with a partition of unity. In the inward collar put
\[
                   u(C(y,t))=f_{t^2}(y)-t b_{\sqrt t}(y).
\]
Tangential and scale derivatives of $f_s$ are bounded. For $b_s$ they are $o(1/s)$ by uniform continuity, subtracting the center value against the differentiated smoothing kernel. Thus $Du$ stays bounded, $u\to f$ and $-\partial_tu\to b$ uniformly. Indeed $\partial_tu=2t(\partial_s f_s)_{s=t^2}-b_{\sqrt t}-(\sqrt t/2)(\partial_s b_s)_{s=\sqrt t}$. On compact subsets of smooth pieces the tangential derivatives tend uniformly to those of $f$. This includes compatible relations there, even when $f$ has corners elsewhere. A cutoff into the interior gives finite action.

\volsub{Higher derivatives}
For smooth data $b_0,\ldots,b_k$ prescribe $D^i u[N,\ldots,N]=b_i$ for $0\le i\le k$, with $b_0$ the value. Choose a smooth cutoff $\chi$ supported in the collar, equal to one near zero. Put
\[
              u(C(y,t))=\chi(t)\sum_{i=0}^k\frac{(-t)^i}{i!}b_i(y).
\]
Extend by zero beyond the collar. Differentiating along the normal line gives the prescribed array. Mixed relations hold if the jet obtained by differentiating this lift satisfies them. The jet is bounded. In both constructions, for either the full finite-action class or the bounded-jet class, the only remaining test is boundedness below of $J$ on that class.

\paperpart{cost}{7}{The cost of the boundary condition on the disk}
Return to $\partial_Nu+u=2x_1$. The harmonic solution has gradient norm one. How large must the gradient be along a sequence whose Dirichlet energy tends to zero? The polynomials $v_j$ on \refpage{first} satisfy $\nn{Dv_j}_\infty\le 2+1/j$. Conversely, along any sequence of smooth competitors with $I\to0$ and bounded gradients the traces are bounded by the law. Uniform Lipschitz bounds give a uniformly converging subsequence. Its limit is a constant $c$ since the gradients tend to zero in $L^2$. On the circle the normal derivatives then converge uniformly to $2x_1-c$. The limiting gradient bound is at least $\max_{|x|=1}|2x_1-c|\ge2$. Taking a subsequence realizing the lower limit proves sharpness.

\volsub{The role of the trace}
For a general law $u_N=H(y,u,D_{\partial\Om}u)$ and an interior limit $v\in W^{1,\infty}(\Om)$ with $C^1$ trace $g$, set $P_g=D_{\partial\Om}g+H(y,g,D_{\partial\Om}g)N$. On a bounded connected smooth domain, for continuous $H$, \companion{364}{Chapter~16, Theorem~6} gives
\[
    \inf_{u_j\to v\ {\rm in}\ L^1}\liminf_j\nn{Du_j}_\infty
        =\max\{\nn{Dv}_\infty,\nn{P_g}_{C(\partial\Om)}\}.
\]
The infimum uses fields smooth inside and $C^1$ up to the boundary satisfying the law. Their traces may vary. One can recover the bound with trace $g$ throughout. For $v=0$ and the Robin law on the disk, the second term is two.

\volsub{Second derivatives}
Return to the Robin law. Take $H^2(D)$ fields satisfying it almost everywhere on the circle. Write $G=\nn{Du}_2$, $K=\nn{D^2u}_2$, counting both mixed entries, and $P=\nn{Du}_{L^2(\partial D)}$. Then
\[
 e(\ell)=\inf\tfrac12(G^2+\ell^2 K^2)\sim2\pi\ell,\qquad
 m(T)=\inf_{K\le T}\tfrac12G^2\sim\frac{2\pi^2}{T^2}
\]
as $\ell\downarrow0$ and $T\to\infty$, respectively.

For the upper bounds use the same $v_j$. Integration gives
\[
      G(v_j)^2=\frac{2\pi}{2j+1},\qquad
      K(v_j)^2=4\pi(j+1+1/j).
\]
Indeed $\Delta v_j=4(j+1)|x|^{2j-2}x_1$. Integrate $-v_j\Delta v_j$ for the first formula. For the second, the divergence of $\Delta v_j Dv_j-D^2v_j Dv_j$ is $(\Delta v_j)^2-|D^2v_j|^2$. Its outer flux on the unit circle is $(\partial_Nv_j)^2$ since $v_j$ vanishes there. Take $j\sim1/(2\ell)$, or take $j=\lfloor T^2/(4\pi)\rfloor-2$ for large $T$.

For the lower bounds we must again allow the trace to vary. By the boundary law and the divergence theorem,
\[
 2\sqrt\pi\,P\ge\int_{\partial D}2x_1u_N\,d\sigma
       =4\pi-2\int_D\partial_1u\,dx\ge4\pi-2\sqrt\pi\,G .
\]
Integrating the divergence of $x|Du|^2$ gives $P^2\le2G^2+2GK$. The integration formulas pass from smooth fields by $H^2$ approximation. Along nearly optimal families the upper bounds give $G\to0$. The first inequality gives $P\ge 2\sqrt\pi-o(1)$, and the second gives $GK\ge2\pi-o(1)$. Now use $(G^2+\ell^2K^2)/2\ge\ell GK$ in the first problem and $K\le T$ in the second.

\paperpart{profile}{7.1}{The equation and the boundary profile}
For each $\ell>0$ the penalized problem has a minimizer. Indeed a minimizing sequence has bounded $G$ and $K$. Subtracting disk averages gives a bounded sequence in $H^2(D)$ by Poincaré's inequality. Its values and normal derivatives have bounded traces in $L^2(\partial D)$. The law $u_N+u=2x_1$ then bounds the subtracted constants as well. The affine trace condition is weakly closed, so weak compactness and lower semicontinuity give a minimizer. The same proof applies to $m(T)$ whenever the class is nonempty. Strict convexity in the gradient gives uniqueness in both cases, since the Robin law fixes the additive constant.

Varying a penalized minimizer within the affine class gives
\[
 \int_D(Du\cdot D\phi+\ell^2 D^2u:D^2\phi)\,dx=0
       \qquad(\phi\in H^2(D),\ \phi_N+\phi=0).
\]
In particular $\ell^2\Delta^2u-\Delta u=0$ in the interior. The trace of $\phi$ can be any smooth function $h$. Indeed, take $\phi((1-s)\xi)=(1+s)h(\xi)$ near the circle and cut off inside. For smooth $u$, integration by parts twice, followed by tangential integration by parts on the circle, gives the second boundary equation
\[
     u_N-\ell^2(\partial_N\Delta u+u_{NN}+\partial_\tau u_{N\tau})=0 .
\]
Here $u_{N\tau}=D^2u[N,\tau]$ and $u_{NN}=D^2u[N,N]$. For $H^2$ fields we use the weak equation above. See \companion{366}{Chapter~16, Theorem~7} and \companion{370}{Corollary~8} for the wider class of laws and the second boundary condition.

\volsub{What equality in the cost estimate implies}
Let $u=u_\ell$ satisfy the Robin law and suppose
\[
              \frac{G^2+\ell^2 K^2}{2e(\ell)}\longrightarrow 1
                   \qquad(\ell\downarrow0).
\]
Then $G\to0$ and $S=G^2/\ell+\ell K^2\to4\pi$. Put $B(\xi)=2\xi_1N(\xi)$ on the circle. Expanding two squares and using the divergence identities on \refpage{cost} gives
\[
 \begin{aligned}
 &\int_{\partial D}|Du-B|^2\,d\sigma
       +\ell^{-1}\int_D|Du-\ell D^2u\,x|^2\,dx\\
 &\qquad\le P^2+4\pi-2\int_{\partial D}2x_1u_N\,d\sigma+S-P^2+2G^2\\
 &\qquad\le S-4\pi+4\sqrt\pi\,G+2G^2\longrightarrow0 .
 \end{aligned}
\]
Here $2\int_D Du\cdot D^2u\,x=P^2-2G^2$ and $|D^2u\,x|\le |D^2u|$. In particular the boundary gradients converge in $L^2$.

Put $V_\ell(t,\xi)=Du_\ell((1-\ell t)\xi)$ for $0<t<L$, with $L$ fixed. The area element is $\ell(1-\ell t)\,dt\,d\sigma$. Thus $V_\ell+(1-\ell t)\partial_t V_\ell\to0$ in $L^2$. Since $\nn{\partial_t V_\ell}_2^2\le\ell K^2/(1-\ell L)$, we may replace $1-\ell t$ by one. Integrating $\partial_t(e^t V_\ell)$ from zero and using the trace limit gives
\[
 Du_\ell((1-\ell t)\xi)\longrightarrow 2e^{-t}\xi_1N(\xi)
      \quad\text{in } H^1((0,L);L^2(\partial D,\R^2))
\]
for every finite $L>0$. The relative error in the energy matters. For $j\sim1/\ell$ the penalized energy of $v_j$ still tends to zero, but $(1-\ell t)^{2j}\to e^{-2t}$ gives a different profile.

The same limit with $e^{-t}$ holds under the constraint $K\le T$ if $G^2/(2m(T))\to1$. Take $\ell=2\pi/T^2$. Then $G^2/\ell\to2\pi$ and $\ell K^2\le2\pi$. Since $2e(\ell)/\ell\to4\pi$, the required energy ratio tends to one.

\paperpart{annulus}{8}{A height estimate without solvability}
Consider the area integral on $A=\{x\in\R^2:1<|x|<2\}$. For $0\le t\le1$ prescribe the trace of the polynomial
\[
             g_t(x)=\frac{2t}{3}(4-|x|^2).
\]
Thus the heights on the inner and outer circles are $2t$ and $0$. We seek a function $u\in C^2(A)\cap C(\overline A)$ satisfying
\[
 \mathcal M u=(1+u_2^2)u_{11}-2u_1u_2u_{12}+(1+u_1^2)u_{22}=0 .
\]
The coefficient matrix at slope $p$ has quadratic form $|\xi|^2+(p_2\xi_1-p_1\xi_2)^2$. It is positive definite at every finite slope.

\smallskip\noindent\textbf{Proposition.}
At $t=0$ there is a solution. For every $t$ each solution satisfies $0\le u\le2t$. At $t=1$ there is no solution.
\begin{proof}
The zero function solves the first problem. At an interior maximum of $u-w$ the gradients agree and $D^2u\le D^2w$. Thus $\mathcal M w\ge0$ there. Taking $w=-\varepsilon |x|^2$ excludes such a maximum for $\varepsilon>0$. On the boundary $u+\varepsilon |x|^2\le2t+4\varepsilon$. Let $\varepsilon$ decrease to zero and use the same argument for $-u$, whose boundary values are nonpositive. This proves both estimates.

We now use only the outer value. Fix $1<a<4$, put $r=|x|$ and set
\[
 w_a(x)=\sqrt{4-a}-\sqrt{r^2-a}\qquad(\sqrt a\le r\le2).
\]
With $d=\sqrt{r^2-a}>0$ the radial derivatives are $w_a'=-r/d$ and $w_a''=a/d^3$. In the radial and tangential directions we obtain
\[
 \mathcal M w_a=w_a''+(1+(w_a')^2)\frac{w_a'}r
                =\frac{a-r^2}{d^3}-\frac1d=-\frac2d<0.
\]
Thus $u-w_a$ cannot have a maximum in the interior of this smaller annulus. At $|x|^2=a$ the point $x$ is interior to $A$. For $h\downarrow0$ the increase of $u-w_a$ from $x$ to $(1+h)x$ is
\[
                  O(h)+\sqrt{a(2h+h^2)}>0
\]
for all sufficiently small $h$. This excludes the inner circle as well. The maximum is therefore zero on $r=2$. In particular $u(\sqrt a,0)\le\sqrt{4-a}$. Continuity gives $2t=u(1,0)\le\sqrt3$, which fails at $t=1$.
\end{proof}
The comparison uses no radial symmetry of $u$ and no derivative at the boundary of $A$. A uniform estimate of the height along the family, even with solvability at its starting point, cannot by itself give existence at the other end.
\volsub{Which estimate is missing?}
The missing gradient bound can be seen within this family. For $0<c<1$ take $u_c(r)=\int_r^2 c(s^2-c^2)^{-1/2}\,ds$. Then $r u_c'/\sqrt{1+(u_c')^2}=-c$, so $u_c$ solves the equation with $t=u_c(1)/2<\operatorname{arcosh}(2)/2<1$. Yet $|u_c'(1)|\to\infty$ as $c\uparrow1$. Thus the height estimate alone does not give $C^1$ compactness, even for solutions. Classical continuation also controls derivatives. See Serrin, p.~868, and Ladyzhenskaya and Uraltseva on the Dirichlet theory under structural and growth assumptions.

On a bounded $C^2$ plane domain the minimal surface equation is solvable for every continuous boundary value precisely when the domain is convex. See \href{https://doi.org/10.1515/crll.1968.229.170}{Jenkins and Serrin} and \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1970.2/ICM1970.2.ocr.pdf\#page=875}{Serrin}, pp.~867--868, equation~(3) with $\Lambda=0$.

\paperpart{stronger}{9}{Three questions about the minimum}
The word “solution” in \href{https://upload.wikimedia.org/wikipedia/commons/6/6d/Hilbert_-_Mathematische_Probleme.pdf\#page=38}{Hilbert's question} admits several readings. We summarize \companion{50}{Chapter~2, Theorem~18}, where the changes of coordinates and the endpoints are proved.

\volsub{First variation and comparison of energies}
The \route{setting}{sequential theorem} controls the action and the interior first variation. For densities and fields smooth up to the boundary, \companion{32}{Chapter~2, Theorem~6} also constructs moderate representatives, that is, nets whose derivatives of each fixed order grow at most polynomially in the reciprocal parameter. The special algebra $\mathcal G(\overline D)$ on the closed disk identifies nets whose differences and all derivatives decay uniformly faster than every power. In $\mathcal G(D)$ the estimates are required only on compact subsets of $D$. See \href{https://doi.org/10.1007/s10440-008-9228-0}{Konjik, Kunzinger and Oberguggenberger}. For continuous nondecreasing $B:[1,\infty)\to[1,\infty)$ the sharp condition for obtaining
\[
             J(u_j)\to m,\qquad B(R(u_j))s_\Om(u_j)\to0
\]
in every such problem with finite infimum is $\int_1^\infty dt/B(t)=\infty$. The choice $B(t)=t$ is the estimate on \refpage{scale}. The \href{https://doi.org/10.5281/zenodo.25312429}{height test} used $\nn{u}_\infty$ in place of the full jet norm. Nonnegative quadratic corrections of vanishing integrated cost on jet balls of radius $B(R)$ make these fields stationary by \companion{23}{Chapter~2, Theorems~1 and~2}.

For an order minimum, $[J(u_\eps)-J(w_\eps)]_+=O(\eps^r)$ for each $r>0$ and each competitor, both nets satisfying the growth conditions of \companion{34}{Chapter~2, Theorem~8}. For finite $m$, such an order minimum exists if and only if $m_j(T)-m=O(T^{-r})$ for each fixed $j\ge1$ and $r>0$. Here $m_j(T)$ is the infimum under the bound $T$ on $\nn{u}_{C^{k+j}}$ and on the density and its derivatives through order $j$ for $|Y|\le jR(u)$. Chapters~11 and~16 apply this to a polynomial integral and to imposed derivative laws.

\volsub{Can one test rule out stationarity?}
Give residuals $T_u$ the topology of convergence on each fixed test. A single $\eta$ with $T_u(\eta)\le-\gamma<0$ for every $u\in\A$ exists exactly when zero lies outside the closed convex hull of these residuals. Indeed strict separation of the point uses a continuous linear functional, hence finitely many test evaluations. Their linear combination is one test. Conversely the inequality persists on the closed convex hull. Integrating along $u+t\eta$ gives $m=-\infty$. Unbounded descent alone need not supply such a test. On $D$ with zero values, $F=|p|^2/2-4z^2$ gives $J(t(1-|x|^2))=-\pi t^2/3$, yet zero is stationary. With full jet convexity and bounded $F_Y$, in the smooth setting of Theorem~18, absence of the test is equivalent to existence of a sequence with residual tending to zero on every test.

\volsub{Does changing the height preserve the equation?}
For the disk example in that theorem, following the two coordinates of \href{https://doi.org/10.5281/zenodo.25753482}{Appendix~A, Theorem~7.14}, set $w(z)=(1+z^2)^{-2}+z^4\sin^2 z$, $a=1/(1+w)$, $H(z)=\int_0^z a$, $G(z)=\int_0^z 1/w$ and $M=H(+\infty)$. On $z=k\pi+s$, $|s|\le\pi/2$, $w(z)\asymp k^{-4}+k^4s^2$ for $k\ge1$. Thus the cell integral of $1/w$ stays bounded below and that of $a$ is $O(k^{-2})$. Hence $G$ maps the line onto itself and $H$ has range $(-M,M)$. For $\lambda\ge0$ use zero boundary values and the density
\[
             1+\tfrac12a(z)^2|p|^2+\lambda(M-H(z)).
\]
Variations in $u$ and $G(u)$ have velocities $\phi$ and $w(u)\phi$. Their sum acts on $v=H(u)$ with velocity $\phi$. Thus every weak star cluster point of $H(u_j)$ in $L^\infty(D)$ under simultaneous stationarity satisfies $-\Delta v=\lambda$ in distributions with $|v|\le M$. The circular mean has the form $c-\lambda r^2/4$. Without a trace it can drop by $2M$, whereas a zero trace leaves only $M$. The corresponding sharp ranges are given on the next page.

\paperpart{ordinary}{10}{When one field is required}
For the preceding disk integral there is a finite generalized minimum for every $\lambda\ge0$. The additional requirements below lead to different thresholds. In the first three rows the two first variations must tend to zero on the same family for every fixed test of the indicated kind.
\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{.99\linewidth}{@{}l@{\extracolsep{\fill}}r@{}}
\toprule
\textbf{Requirement}&\textbf{Range}\\
\midrule
Interior tests, unrestricted action&$\lambda\le8M$\\
Interior tests, bounded action or a minimizing family&$\lambda\le4M$\\
Smooth zero-trace tests, unrestricted action&$\lambda\le4M$\\
Smooth attainment, Euler equality in $\mathcal G(\overline D)$ or an order minimum&$\lambda<4M$\\
\bottomrule
\end{tabular*}
\end{center}
Each alternative in a row has the indicated range separately. Euler equality in the last row concerns the original equation on the \emph{closed} disk. With only interior tests and unrestricted action the two equations can even hold in $\mathcal G(D)$ through $\lambda=8M$.

The zero-trace Poisson solution is $\lambda(1-|x|^2)/4$. At $\lambda=4M$ it reaches $M$ at the origin, where it cannot be inverted by $H^{-1}$. For $\lambda<4M$ the inverse is smooth on the range and gives a smooth minimizer. Constructing families that reach the closed thresholds is a separate step in \companion{50}{Chapter~2, Theorem~18}.

\volsub{A finite infimum without a weak solution}
In the plane Hilbert considers an analytic $F(x,z,p)$ with $\det F_{pp}>0$. For minimization take the positive definite sign. Even $F_{pp}=I$ leaves open what happens at large heights. On a bounded connected smooth domain let $\lambda_1$ be the first Dirichlet eigenvalue, with positive eigenfunction $\phi$. On $H^1_0(\Om)$ put
\[
 J(u)=\int_\Om\left[\tfrac12(|Du|^2-\lambda_1u^2)+\sqrt{1+u^2}-u\right]dx .
\]
The quadratic form is nonnegative by the definition of $\lambda_1$. The last two terms have strictly positive sum, strictly convex in $u$. Thus $J$ is strictly convex and positive. Yet $J(t\phi)\to0$ as $t\to+\infty$. The quadratic part vanishes and the remaining integrand decreases to zero under the bound one. Moreover
\[
       \delta J(u)[\phi]=
       \int_\Om\left(\frac{u}{\sqrt{1+u^2}}-1\right)\phi\,dx<0 .
\]
The eigenfunction identity cancels the other terms. This test is legitimate by density, since the coefficient of $\phi$ is bounded. There is no weak solution in $H^1_0(\Om)$. See \companion{13}{Chapter~1, p.~13}.

For competitors smooth up to the boundary with zero trace the same infimum is finite, so the \route{setting}{sequential theorem} applies. The sequence $t\phi$ illustrates why a finite infimum alone gives no compactness of the heights. We next ask when the infimum is attained in the space where it was taken.

\volsub{Why the lower bound is a separate hypothesis}
For the density $\sqrt{1+z^2+|p|^2}-4z$ on the disk, let $\eta=1-|x|^2$. Then $|Y_\eta|=1+|x|^2$ and
\[
           \int_D (|Y_\eta|-4\eta)\,dx
               =3\pi/2-2\pi=-\pi/2 .
\]
Approximate $\eta$ in $W^{1,1}_0$ by compactly supported smooth functions. The integral stays negative for a sufficiently close approximation. The triangle inequality on \refpage{scale} then gives uniform descent even with both value and normal derivative fixed. Compare \companion{52}{Chapter~2, p.~52}.

\paperpart{direct}{10.1}{Attainment with prescribed data}
Let $X$ be a real reflexive Banach space, $A\subset X$ nonempty and weakly sequentially closed, and $J:A\to(-\infty,+\infty]$ finite somewhere. Suppose
\[
       u_j\rightharpoonup u,\quad u_j,u\in A
       \quad\Longrightarrow\quad J(u)\le\liminf_j J(u_j).
\]

\stephead{The direct method}
If $J$ is coercive on $A$, it has a finite minimum on $A$. In fact it suffices that $S_c=\{u\in A:J(u)\le c\}$ be nonempty and bounded for one real $c$.
See \href{https://people.math.ethz.ch/~struwe/Skripten/Struwe_Calculus_of_Variations.pdf\#page=5}{Struwe, \emph{Calculus of Variations}, Theorem~1.1.1} and \companion{13}{Chapter~1, Theorem~1}.

\stephead{Proof}
Coercivity means $J(u)\to+\infty$ as $\nn u_X\to\infty$ in $A$. Choose $c$ to be the value at any finite competitor. This gives the stated sublevel bound. Now assume only that bound. Write $m=\inf_A J$. If $m=c$, each point in $S_c$ minimizes. If $m<c$, any minimizing sequence eventually belongs to $S_c$, even if $m=-\infty$. Reflexivity gives a weakly convergent subsequence. Its limit $u$ lies in $A$ by closure and satisfies $m\le J(u)\le m$ by lower semicontinuity. Since $J$ never takes the value $-\infty$, the minimum is finite.

\volsub{How the limit retains the data}
Let $B:X\to Y$ be continuous linear into a normed space. Let $A(g)=\{v:Bv=g\}$ and $J:A(g)\to(-\infty,+\infty]$. Require a lift $Ba=g$ with $J(a)<\infty$. Every $y^*\in Y^*$ gives a weakly continuous test $y^*B$. Thus $Bu_j=g$ passes to the limit because $Y^*$ separates points. If the sublevel at $a$ in $A(g)$ is bounded and all sublevels there are norm closed and convex, separation makes them weakly closed. This gives the lower semicontinuity just used. Hence some $u$ satisfies
\[
                  Bu=g,\qquad J(u)=\inf_{Bv=g}J(v).
\]

\volsub{Several prescribed derivatives}
On a bounded smooth domain take $X=W^{k,p}(\Om;\R^q)$, $1<p<\infty$. Let $B$ give the traces through order $k-1$ and prescribe all of them from one $a\in X$. For continuous $F$ convex in the full jet, assume
\[
           c|D^ku|^p-C\le F(x,j^ku)\le C(1+|j^ku|^p),\qquad c>0 .
\]
The upper bound gives $J(a)<\infty$. The lower bound controls $D^ku$ on a sublevel. Apply Poincaré successively to the derivatives of $u-a$ of orders $k-1,\ldots,0$, all of trace zero. This bounds the full norm. Norm convergence gives a subsequence of jets converging almost everywhere. Fatou applied to $F+C$ gives closed sublevels, and convexity gives their convexity. The trace theorem gives continuity of $B$. This proves attainment for compatible data.

\volsub{The order of the trace}
For $k=2$ this argument permits both a value and a normal derivative. The lift fixes the tangential derivatives through the value. At $k=1$ the same argument gives the value alone. In particular there is no continuous map on $H^1(D)$ giving the classical normal derivative of every smooth field. The polynomials $v_j$ on \refpage{first} tend to zero in $H^1$, while their normal derivatives are all $2x_1$.

\smallskip\noindent In Lean, \file{direct_method} and \file{minimum_of_bounded_sublevel} prove the abstract assertions. The theorems \file{boundary_minimum} and \file{boundary_minimum_of_closed_convex_sublevels} apply to a continuous linear $B$. The higher-order example uses the classical Sobolev trace and Poincaré theorems. See \companion{14}{Chapter~1, Corollary~2}.

\paperpart{gradient}{10.2}{Convexity in the gradient alone}
Consider the prescribed-value problem discussed by
\href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1974.1/ICM1974.1.ocr.pdf\#page=111}{Bombieri, \emph{Variational Problems and Elliptic Equations}, Section~III}, and
\href{https://web.math.unifi.it/users/marcellini/lavori/reprints/1997_Marcellini_Boll_Un_Mat_Ital_Alcuni_recenti_sviluppi_nei_problemi_19-simo_e_20-simo_di_Hilbert.pdf\#page=4}{Marcellini (1997), Section~2}. Take a bounded Lipschitz domain in dimension $n\ge2$ and $G\in W^{1,1}(\Om;\R^q)$. Put
\[
 X_g=G+W^{1,1}_0,\quad g=\operatorname{Tr}G,\quad
 J(u)=\int_\Om F(x,u,Du)\,dx,\qquad m=\inf_{X_g}J .
\]
Assume that $F$ is finite, measurable in $x$, continuous in $(z,\xi)$ for almost every $x$ and convex in $\xi$. Suppose $F\ge-h(x)$ with $h\in L^1$ and $U=\{u\in X_g:J(u)<\infty\}$ is nonempty.

\stephead{Attainment criterion}
There is a minimizer in $X_g$ if and only if some minimizing sequence has uniformly integrable gradients, that is,
\[
            \lim_{R\to\infty}\sup_j
                 \int_{\{|Du_j|>R\}} |Du_j|\,dx=0 .
\]
See \companion{140}{Chapter~5, Theorem~7}. No convexity in the height $z$ is required.

\stephead{Proof}
A minimizer gives a constant sequence. Conversely, by Dunford--Pettis pass to a subsequence with $Du_j\rightharpoonup P$ in $L^1$. Poincaré applied to $u_j-G$ bounds $u_j$ in $W^{1,1}$. Compact embedding gives $u_j\to u$ in $L^1$ along a further subsequence. The pairs $(v,Dv)$ with $v\in X_g$ form a norm-closed affine set in $L^1\times L^1$ by completeness of $W^{1,1}_0$. This set is weakly closed. Hence $P=Du$ and $\operatorname{Tr}u=g$.

Apply \href{https://doi.org/10.1137/0315035}{Ioffe's lower semicontinuity theorem} to $F+h\ge0$. The height converges strongly, the slope weakly, and convexity is needed only in the latter variable. Subtracting $\int h$ gives $J(u)\le\liminf_j J(u_j)=m$. We give the lower estimate directly on the next page.

\volsub{A sufficient growth condition}
Suppose $F(x,z,\xi)\ge\Psi(|\xi|)-h(x)$ with $\Psi\ge0$ and $\Psi(t)/t\to\infty$. Given $\eps>0$, choose $R$ so large that $t\le\eps\Psi(t)$ for $t>R$. Along a minimizing sequence in $U$,
\[
 \int_{\{|Du_j|>R\}}|Du_j|\,dx
 \le\eps\int_\Om(F(x,u_j,Du_j)+h)\,dx
 \le\eps\big(\sup_i J(u_i)+\nn h_1\big).
\]
The right hand side tends to zero with $\eps$, so a minimum exists. In particular one may take $\Psi(t)=ct^r$, $c>0$, $r>1$. The estimate must hold uniformly in the height. The negative quadratic term in the \route{ordinary}{eigenvalue example} prevents it there.

\volsub{An example with two preferred heights}
Take a scalar field with the trace of $G\in W^{1,2}$ and set
\[
          F(z,\xi)=|\xi|^2+\frac{(z^2-1)^2}{1+z^2}.
\]
The potential is zero at $\pm1$ and one at zero. Thus convexity in the height fails. Yet $0\le F-|\xi|^2\le 1+z^2$, so $G$ is a finite competitor and the estimate with $r=2$ applies. The minimizer has square integrable gradient. The truncations of $u-G$ have zero trace and bounded $L^2$ gradient norms. Poincaré bounds their $L^2$ norms, so $u-G\in W^{1,2}_0$ by weak compactness. Thus the minimum is attained also in $G+W^{1,2}_0$.

\paperpart{tailtest}{10.3}{The lower estimate and a test by infima}
Write $H=F+h\ge0$ for the lower estimate. Pass to a subsequence realizing the lower limit, with $u_j\to u$ almost everywhere and $\xi_j=Du_j\rightharpoonup\xi=Du$ in $L^1$. Fix $\eps>0$. At almost every $x$ suppress $x$ and take a supporting linear form $L$ for $H(u,\cdot)$ at $\xi$. For all sufficiently large $j$,
\[
       H(u,\xi)+L(q-\xi)\le H(u_j,q)+\eps(1+|q|)
                         \quad\text{for all }q .
\]
Indeed on $|q-\xi|\le1$ the uniform error between the two densities tends to zero by continuity. If it is at most $\delta$ and $t=|q-\xi|>1$, write $\xi+(q-\xi)/t$ as a convex combination of $\xi$ and $q$. Convexity at height $u_j$ bounds $H(u_j,q)$ below by $tH(u_j,\xi+(q-\xi)/t)-(t-1)H(u_j,\xi)$. Inserting the two errors and using the supporting plane costs at most $2t\delta$. Choose $2\delta(1+|\xi|)\le\eps$.

By Mazur's lemma take finite convex combinations of $\xi_j$, $j\ge n$, converging to $\xi$ in $L^1$ and along a subsequence almost everywhere. With the same coefficients combine $H(u_j,\xi_j)+\eps(1+|\xi_j|)$. The inequality gives a pointwise lower limit at least $H(u,\xi)$. There is no need to integrate $L$. Indeed the supporting linear term tends to zero pointwise after taking the combinations. Fatou gives
\[
 \int_\Om H(u,\xi)\,dx\le \liminf_j\int_\Om H(u_j,\xi_j)\,dx+
          \eps\big(|\Om|+\sup_j\nn{\xi_j}_1\big).
\]
Let $\eps\downarrow0$ and subtract $\int_\Om h$.

\volsub{A criterion in terms of values alone}
Return to the original action. Write $a(\xi)=\sqrt{1+|\xi|^2}$,
$A(u)=\int_\Om a(Du)$ and $B_R(u)=\int_\Om(a(Du)-R)_+$. The preceding attainment criterion is equivalent to the existence of positive integers $R_1,R_2,\ldots$ such that
\[
 \sup_{n\ge1}\inf_{u\in U}
 \left[n(J(u)-m)+A(u)+\max_{1\le l\le n}l B_{R_l}(u)\right]<\infty .
\]
Here the maximum follows integration. Each infimum uses only finitely many thresholds. The same sequence of thresholds must work for all $n$.

Indeed $|\xi|\le a(\xi)\le1+|\xi|$. Uniform integrability lets us choose $lB_{R_l}\le1$ throughout a minimizing sequence, on which $A$ is bounded. For fixed $n$ let the action tend to $m$. Conversely choose $u_n$ with bracket bounded by a common $C$. Then $J(u_n)-m\le C/n$ and $B_{R_l}(u_n)\le C/l$ for $n\ge l$. On $\{a>2R_l\}$ one has $a\le2(a-R_l)$. First take $l$ large and then increase the cutoff to handle the finitely many $n<l$. This proves uniform integrability and hence attainment.

\volsub{The trace class in the formal statement}
In Lean, \file{dirichlet_iff} uses this test by infima. The class consists of pairs in
\[
 (G,DG)+\overline{\{(\phi,D\phi):\phi\in C_c^\infty(\Om;\R^q)\}}^{\,L^1\times L^1}.
\]
Convergence of both entries preserves the weak derivative by testing against compactly supported smooth functions. This is exactly the class of jets of $G+W^{1,1}_0$ by definition. Its identification with fields of prescribed classical trace on Lipschitz domains uses the trace theorem. The equivalence with the tail limit on \refpage{gradient} is proved above. The growth cases are \file{dirichlet_superlinear} and \file{dirichlet_power}.

\paperpart{stronglimit}{10.4}{Which field does a minimum represent?}
Return to the first-order problem of \route{setting}{Section~1}. Take a smooth lift $g$ and suppose $\A\subset X_g=g+W^{1,p}_0$ is dense in $X_g$, $1<p<\infty$. This holds, for example, for $g+C_c^\infty$. Suppose $F$ is $C^2$ near $\overline\Om\times E$, jointly convex in $Y=(z,\xi)$ and strictly convex in $\xi$ for fixed $(x,z)$, with
\[
 c|\xi|^p-C\le F(x,z,\xi)\le C(1+|z|^p+|\xi|^p),\qquad c>0 .
\]

\stephead{Identification}
The infimum over $\A$ equals the minimum over $X_g$. Each minimizing point $P$ of $Z$ or $K$ determines a Sobolev minimizer $u$ by
\[
                   \mu_P=(x,\sigma Y_u(x))_\#(dx|_\Om).
\]
Every such $u$ occurs. Every recovery sequence for $P$ converges strongly to $u$ in $W^{1,p}$. On $K$ this holds for every representative at a minimum. See \companion{68}{Chapter~2, Theorem~30}.

\stephead{Proof}
Difference quotients in opposite unit directions at distance $1+|Y|$ and convexity give $|F_Y|\le C_1(1+|Y|^{p-1})$. Thus strong $L^p$ convergence of jets gives convergence of densities in $L^1$ and derivatives in $L^{p/(p-1)}$ by uniform integrability. This proves continuity of the action. The \route{direct}{direct method} gives a minimizer, and density gives equality of the infima.

From any minimizing sequence $v_j$ in $X_g$ extract a weakly convergent subsequence with limit $u$, a minimizer. Compact embedding gives $v_j\to u$ in $L^p$. Set $Y_*=Y_u(x)$ and, suppressing $x$, put
\[
 D(Y)=F(Y)-F(Y_*)-F_Y(Y_*)\cdot(Y-Y_*)+|z-u|^p .
\]
This is nonnegative. Equality forces $z=u$ and then $\xi=Du$ by strict convexity. Weak convergence makes the integrated linear term tend to zero. Hence $\int D(Y_{v_j})\to0$. Young's inequality bounds the linear term in absolute value by $\eps|Y-Y_*|^p+C_\eps(1+|Y_*|^p)$. Absorbing the first term using the two lower bounds gives
\[
          |Y-Y_*|^p\le C_2 D(Y)+C_3(1+|Y_*|^p).
\]
Pass to a subsequence with defect tending to zero almost everywhere. The jets are then pointwise bounded there and their only possible limit is $Y_*$. The estimate gives uniform integrability of their $p$th powers, hence strong convergence.

For a recovery sequence all such limits have the same graph measure by bounded continuous testing. The measure determines $Y_u$ almost everywhere since $\sigma$ is injective. This proves convergence of the whole sequence. Conversely approximate a minimizer strongly in $\A$ and take a cluster point of the observations. Finally \route{comparison}{Section~4} gives recovery for every representative on $K$.

\volsub{What density contributes}
Every sequence of Sobolev minimizers has a strongly convergent subsequence by the proof just given. On this compact set the graph measure depends continuously and injectively on $u$. Its inverse on the image is continuous. Thus the association $P\mapsto u$ is a continuous surjection. If $F$ is strictly convex along every segment with different gradients at its ends, two minimizers have the same gradient by the midpoint inequality. The trace then fixes their difference.

In Lean, \file{five_dirichlet} treats the two full classes and their observation spaces for smooth ambient data. The theorem \file{on_observation_closure} in \file{PowerConcrete} uses the joint $L^p$ closure of smooth compact shifts and trials containing those shifts. Without norm density and continuity one must compare the infima separately. \companion{618}{Appendix~A} treats this question.

\paperpart{natural}{10.5}{A boundary energy and an imposed law}
Let $\Om$ be smooth, bounded and connected. Prescribe the trace of a smooth $g$ on a closed part $\Gamma$ of the boundary, leaving $\Sigma=\partial\Om\setminus\Gamma$ free. Assume a smooth interface when both parts occur. Put
\[
 V=\{\phi\in W^{1,p}:\operatorname{Tr}\phi=0\text{ on }\Gamma\},
 \quad X=g+V,\qquad
 J(u)=\int_\Om F(x,u,Du)\,dx+\int_\Sigma G(y,u)\,dS .
\]
Use the bulk assumptions of \route{stronglimit}{Section~10.4} and take $G$ smooth up to the boundary, convex in its second variable, with $|G(y,z)|\le C(1+|z|^p)$. Suppose the sublevels in $X$ are bounded. Trace continuity into $L^p$ and the same difference quotient estimate give a continuous convex action. The \route{direct}{direct method} gives a minimizer. Differentiating along $\pm\phi$ and, conversely, using the supporting plane, we obtain
\[
 u\in\arg\min_X J\quad\Longleftrightarrow\quad
 u\in X,\quad
 \int_\Om(F_z\cdot\phi+F_\xi:D\phi)\,dx+
 \int_\Sigma G_z\cdot\phi\,dS=0\quad(\phi\in V).
\]
For a smooth field, interior tests give $\operatorname{div}F_\xi=F_z$ and the remaining tests give $F_\xi N+G_z=0$ on $\Sigma$. See \companion{73}{Chapter~2, Theorem~32}.

For a scalar field with $F=|\xi|^2/2$ and $G=az^2/2-fz$ this is $u_N+au=f$. For pure Neumann data ($\Gamma$ empty, $a=0$), testing with one forces $\int_{\partial\Om}f=0$. Conversely for smooth $f$ of mean zero minimize on the mean-zero subspace of $H^1$. The trace estimate and Poincaré bound the linear term by $C\nn{Du}_2$, giving bounded sublevels there. Constants leave the action unchanged, so this gives all tests and uniqueness up to constants.

\volsub{What changes if the derivative is prescribed?}
Let $\mathcal B$ be the smooth fields with the prescribed values, and $\A$ those satisfying also $u_N=H(y,u,D_\tau u)$ on $\Sigma$, for $H$ smooth on all boundary jets. Given $v\in\mathcal B$, add in inward coordinates $x=y-sN(y)$
\[
       s\chi(s/\delta)\,[v_N(y)-H(y,v(y),D_\tau v(y))],
\]
where $\chi$ is smooth, one near zero and zero beyond one. The correction has zero trace and its outer derivative cancels the discrepancy. For fixed $v$ its gradient stays bounded in a collar of vanishing volume. Thus the action tends to $J(v)$ and the two smooth infima agree. Consequently
\[
       \arg\min_{\A}J=\A\cap\arg\min_{\mathcal B}J .
\]
The intersection can be empty, as on \refpage{first} for the bulk energy alone. For the sequential result drop convexity and keep $C^2$ densities. For $|H|\le C(1+|u|+|D_\tau u|)^\gamma$, $\gamma\ge1$, \companion{66}{Chapter~2, Theorem~29} gives, for finite $m$, a generalized minimum along whose representatives the displayed first variation tends to zero for smooth tests in $V$ of $C^1$ norm $O(R^{1/\gamma})$, with $R=1+\nn{(v,Dv)}_\infty$.

\volsub{Why the mixed tests are available}
For a smooth interface one may approximate tests in $V$ by smooth tests vanishing on $\Gamma$. In flattened coordinates take polar coordinates $(r,\theta)$ in the half-plane transverse to the interface. On almost every semicircle the trace vanishes at the Dirichlet end. Poincaré in $\theta$ and $|\partial_\theta\phi|\le r|D\phi|$ give $\phi/r\in L^p$ locally. Cutting off on $r<2\delta$ with derivative at most $C/\delta$ costs $o(1)$ in $W^{1,p}$. Away from the interface use zero-trace approximation on fixed patches and ordinary smoothing on free patches. The collar correction above tends to zero in $W^{1,p}$ for each smooth trial. Hence the smooth constrained infimum equals the Sobolev minimum.

\paperpart{exacttrace}{10.6}{Does the normal derivative survive?}
In \route{stronglimit}{Section~10.4} prescribe both $v=g$ and $v_N=b$ on the whole boundary, with smooth data. Take all smooth trials satisfying both conditions. The collar correction on \refpage{natural} proves density in $X_g$. Hence the Sobolev minimizers are unchanged. Fix one of them, $u$.

\stephead{A trace criterion}
There are smooth trials $v_j\to u$ strongly in $W^{1,p}$ for which \emph{both} laws hold on common shrinking collars in the sense of \route{imposed}{Section~6} precisely when
\[
  \omega(\delta)=\operatorname*{ess\,sup}_{y\in\partial\Om,\ 0<r<\delta}
     |Du(C(y,r))N(y)-b(y)|\longrightarrow0 .
\]
In the graphs retain the actual depth $r$ as a coordinate, in place of its rescaling by the size of the jet. The criterion says precisely that some minimizing point over $u$ has only the prescribed readings at depth zero in both graphs. Indeed a failure of the common collar estimate gives points with $r_j\to0$ and errors bounded away from zero. By compactness these give an extra reading in the limiting graph. Conversely any such reading is approached by graph points with a persistent error. For $u\in C^1(\overline\Om)$ it says exactly $u_N=b$. See \companion{70}{Chapter~2, Corollary~31}.

\stephead{Necessity}
A recovery sequence for such a point converges strongly by \route{stronglimit}{Section~10.4}. Pass to almost everywhere convergence in the collar. For each tolerance the uniform estimate holds on a fixed collar along a tail, hence almost everywhere there for the limit. The inverse compression is uniformly continuous on a compact neighborhood of the compressed data inside the open cube.

\stephead{Sufficiency}
Choose a smooth $w$ equal to $g(y)-rb(y)$ near the boundary. The remainder $f=(u-w)\circ C$ has zero trace and $|\partial_r f|\le\omega(\delta)$ for almost every pair with $0<r<\delta$. Extend by zero to negative depths. Zero trace makes this a local $W^{1,p}$ extension.

In boundary charts convolve with a nonnegative smooth unit mollifier of radius $\eps$ and evaluate at depth $r-2\eps$. Use a smooth partition of unity in $y$ alone. The result $f_\eps$ vanishes for $r<\eps$ and converges to $f$ in $W^{1,p}$ on a smaller collar. Every sampled depth is below $r$, and the partition contributes no radial derivative. Thus $|\partial_r f_\eps|\le\omega(\delta)$ for $0<r<\delta$. Join $w+f_\eps$ to smooth interior approximations by a fixed cutoff. The trials converge strongly, hence in energy. Their normal error is at most $\omega(\delta)$ and the value error at most $\delta(\nn b_\infty+\omega(\delta))$ near the boundary. Any cluster point of their observations therefore has the required readings.

\volsub{A law on the free part}
For a $C^1$ minimizer in \route{natural}{Section~10.5}, the analogous common collar condition on the free part is equivalent to the law there and to $C^1$ recovery with the law imposed. Necessity follows by continuity from almost everywhere convergence in the collar. For sufficiency approximate $u$ in $C^1$ to error $\delta^2$ by a smooth field. Within boundary distance $2\delta$ of $\Gamma$, the trace of $u-g$ is $o(\delta)$ and its tangential derivative is $o(1)$, since both vanish on $\Gamma$. Cut off the trace discrepancy of the approximation in this strip with derivative $O(1/\delta)$. Extend it constantly along normals with a fixed cutoff in depth, and subtract it. The cost in $C^1$ is $o(1)$.

The remaining normal discrepancy tends uniformly to zero on $\overline\Sigma$. Localize it to a neighborhood where it is still small, then use the correction on \refpage{natural}. Its normal derivative is small by construction. Choose its width last so the tangential derivative is at most $\delta$. This gives $C^1$ convergence, hence uniform convergence of the two observations. See \companion{74}{Chapter~2, Corollary~33}.

\paperpart{equation}{10.7}{Solvability when the energy has no minimum}
On the disk change the law on \refpage{first} to $u_N-u/2=f$. The Robin action on constants $t$ is $-\pi t^2/2-t\int_{\partial D}f$, unbounded below. Nevertheless there is exactly one harmonic solution with $H^1$ trace for every $f\in L^2$. The harmonic extension of $e^{ik\theta}$ is $r^{|k|}e^{ik\theta}$. Thus the trace coefficients are $f_k/(|k|-1/2)$, which define an $H^1$ function since the denominators are nonzero and grow linearly. For $f=\tfrac12\cos\theta$ one gets $u=x_1$.

\volsub{The Poincar\'e problem}
Let $\Om$ be a bounded smooth plane domain. Denote the normal derivative of the harmonic extension of $v$ by $\Lambda v$. In oriented arc length coordinates consider
\[
             Tv=A\Lambda v+B\partial_\tau v+cv=f,
             \qquad T:H^1(\partial\Om)\to L^2(\partial\Om).
\]
For continuous real $A,B$ and bounded measurable $c$, \companion{398}{Chapter~17, Theorem~17} gives a Fredholm operator exactly when $A+iB$ never vanishes. Its index then is $-2\sum_\Gamma\operatorname{wind}_\Gamma(A+iB)$ over oriented boundary components. On a circle the normal derivative has multiplier $|k|$, the tangential derivative $ik$. Dividing the principal part by $|k|$ on nonzero modes gives $A+iB$ at positive frequencies and $A-iB$ at negative ones. The positive modes contribute minus the winding of the first factor, the negative modes plus the winding of the second. For real coefficients the two windings are opposite. Chapter~17 proves the reduction to circles, including the orientation on inner components. The term $cv$ is compact by the compact inclusion into $L^2$.

Closed range now gives the precise test. The datum must be orthogonal to every $\psi\in L^2$ satisfying $\Lambda(A\psi)-\partial_\tau(B\psi)+c\psi=0$ in distributions. Indeed, moving $\Lambda$ by Green's identity and integrating the tangential derivative by parts identifies these $\psi$ with the orthogonal complement of the range. There are finitely many independent conditions. When they hold, uniqueness is equivalent to triviality of the kernel. Even at common zeros a solution of norm at most $M$ exists exactly when
\[
         |\langle f,\psi\rangle|\le M\nn{T^*\psi}_{H^1}\quad(\psi\in L^2).
\]
Necessity follows by pairing with $\psi$. Conversely the inequality makes $T^*\psi\mapsto\langle f,\psi\rangle$ well defined and bounded on the adjoint range. Extend without increasing its norm and take the Riesz representative $v$. Then $\langle Tv-f,\psi\rangle=0$ for every $\psi$.

\volsub{Prescribed values}
For $(-\Delta-\lambda)u=h$ on a smooth bounded domain, $h\in L^2$, let $w$ be the harmonic extension of continuous boundary data $g$. Seek $u=w+v$, $v\in H^2\cap H^1_0$. The Dirichlet spectral theorem applied to $h+\lambda w$ gives solvability precisely when
\[
       \int_\Om h\phi\,dx=\int_{\partial\Om}g\,\partial_N\phi\,dS
            \qquad(-\Delta\phi=\lambda\phi,\ \phi|_{\partial\Om}=0).
\]
Indeed Green's formula for smooth data gives $\lambda\int w\phi=-\int g\,\partial_N\phi$, and uniform approximation preserves it. Off the spectrum the solution is unique, even above the first eigenvalue. See \companion{400}{Chapter~17, Corollary~18}.

For $g=h=0$ and $\lambda>\lambda_1$, the quadratic action evaluated at $t\phi_1$ equals $(\lambda_1-\lambda)t^2\nn{\phi_1}_2^2/2$, where $\phi_1$ is a first eigenfunction. Thus nonresonant solvability above $\lambda_1$ cannot follow from a finite minimum of this action.

\paperpart{nonlinear}{10.8}{A nonlinear law for the normal derivative}
Which laws can be obtained from a boundary potential? Under the smoothness and convexity assumptions of \route{natural}{Section~10.5}, write $Q N=0$ for the tangential gradient and set
\[
        b(y,z,Q)=-F_\xi(y,z,Q+H(y,z,Q)\otimes N)N .
\]
The condition $u_N=H(y,u,D_\tau u)$ agrees at every jet with the natural condition precisely when $b(y,z,Q)=G_z(y,z)$. Indeed for fixed $y,z,Q$ the function
\[
        t\longmapsto F(y,z,Q+t\otimes N)+G_z(y,z)\cdot t
\]
is strictly convex and coercive, so its unique critical point must be the proposed normal derivative. Thus any dependence of $b$ on $Q$ rules out such a potential. For smooth data, if $b$ is independent of $Q$, $D_zb$ is symmetric positive semidefinite and $|b|\le C(1+|z|^{p-1})$, take $G(y,z)=\int_0^1 b(y,tz,0)\cdot z\,dt$. Symmetry gives $G_z=b$ by differentiation. See \companion{76}{Chapter~2, p.~76}.

\volsub{An equation between two barriers}
For a scalar field on a smooth bounded plane domain put
\[
 E_F u=\operatorname{div}F_\xi(x,u,Du)-F_z(x,u,Du),\qquad
 Lu=u_N-H(y,u,u_\tau).
\]
Assume $H$ continuous, $F$ smooth and $F_{\xi\xi}>0$ at every finite slope. Suppose smooth $a\le d$ satisfy $E_Fa\ge0\ge E_Fd$ inside and $La\le0\le Ld$ on the boundary. The barriers bound the height.

In the next three cases assume that, on each bounded slope interval, $H$ has a common modulus $\omega$ in $(y,z)$ on the height band with $\int_0^1\omega(t)^2t^{-2}\,dt<\infty$. For $F=F(\xi)$, \companion{529}{Chapter~28, Theorem~1} gives a bounded $BV_{\rm loc}$ field between the barriers, smooth on an open set of full area, satisfying the divergence equation with the density of its gradient. Its boundary trace $v$ is of bounded variation. With $q$ the arc length density of $D_\tau v$, the gradient tends nontangentially to $q\tau+H(y,v,q)N$ almost everywhere. A corresponding result holds for jointly convex $F(z,\xi)$. For $F(x,z,\xi)$ one sufficient condition on the band is $|F_z|=o(W)$ uniformly in $x,z$ as $|\xi|\to\infty$, where
\[
 W=1+|\xi|+|F|+\xi\cdot F_\xi-F+F(x,z,0).
\]
Convexity in $\xi$ gives $\xi\cdot F_\xi-F+F(x,z,0)\ge0$. See \companion{561}{Chapter~30, Theorems~1 and~2} for the local integrability and boundary conclusions.

For general $F$ and continuous $H$, \companion{573}{Chapter~30, Corollary~5} gives the derivative law for equations modified above arbitrarily large slopes. The barriers are unchanged since their gradients are bounded. For the original equation \companion{574}{Theorem~6} gives an upper semicontinuous $U$ between them. Upper tests $\phi$ satisfy $E_F\phi\ge0$ inside and $L\phi\le0$ on the boundary. Lower tests for the lower envelope satisfy the reverse inequalities. The envelopes can differ. These tests alone give no gradient trace.

\volsub{From a weak flux to a pointwise law}
In the mixed variational problem, suppose on an open patch $U\Subset\Sigma$ that
\[
 \delta^{-1}\int_0^\delta\int_U|Du(C(y,r))-P(y)|^p\,dS\,dr\longrightarrow0
 \qquad(P\in L^p(U)).
\]
Averaging the heights over this collar identifies the tangential derivative of the trace with the tangential part of $P$. Integration in $r$ identifies its normal difference quotient with $PN$ in the limit. Under the growth bounds the stresses converge in the rescaled collar in $L^{p/(p-1)}$. Thus the weak boundary equation gives $F_\xi(y,\operatorname{Tr}u,P)N+G_z(y,\operatorname{Tr}u)=0$ almost everywhere. The test for a potential now applies. See \companion{76}{Chapter~2, Section~25}.

\paperpart{area}{10.9}{Least area with prescribed values}
Let $\Om$ be a bounded connected Lipschitz domain. Prescribe the trace of $G\in W^{1,1}(\Om)$ and write $P=DG$. The area integrand has only linear growth, so the superlinear estimate in \route{gradient}{Section~10.2} does not apply. For $0\le r\le1$ put
\[
 V(r)=\sup_{\operatorname{div}b=0,\ |b|\le r}
            \int_\Om \big(a(b)+P\cdot b\big)\,dx,\qquad
 a(b)=\sqrt{1-|b|^2}.
\]
The divergence is distributional. Let $p$ maximize at one and put $Q=p/a(p)$. Then
\[
 V(1)=\inf_{u-G\in W^{1,1}_0}\int_\Om\sqrt{1+|Du|^2}\,dx,\qquad
 V'_-(1)=\inf_{u-G\in W^{1,1}_0}\nn{Du-Q}_1 .
\]
In particular a weak minimal graph with the prescribed trace exists precisely when $V'_-(1)=0$. See \companion{576}{Chapter~31, Theorem~1}.

\stephead{Proof}
The subspace $S=D W^{1,1}_0$ is closed in $L^1$ by Poincaré. Its annihilator consists of bounded divergence-free fields. The convex conjugate of $\sqrt{1+|\xi|^2}$ equals $-a$ on the unit ball and $+\infty$ outside, by maximization along rays. Truncating the maximizing slopes and taking limits gives the integral conjugate. The area integral is Lipschitz on $L^1$, so Fenchel duality on $P+S$ gives the first identity. The dual objective is weak star upper semicontinuous by conjugacy. Compactness gives a maximizer and strict concavity gives uniqueness.

Take difference quotients at $p$ toward any admissible $b$ at radius one. For $a$ the quotients increase as the step decreases and are bounded below by $-1$. Toward zero their limit is $|p|^2/a(p)$, infinite on $|p|=1$. Optimality and monotone convergence give integrability of this limit. Hence $|p|<1$ almost everywhere and $Q\in L^1$. For general $b$ the same argument gives
\[
 \int_\Om(P-Q)\cdot b\le\int_\Om(P-Q)\cdot p=:d .
\]
Distance duality identifies $d$ with the distance to $P+S$ from $Q$. The supporting plane at $p$ applied to $rb$ gives $V(r)\le V(1)-(1-r)d$. Testing with $rp$ gives the reverse limiting bound. Thus $V'_-(1)=d$.

If $d=0$, closedness gives $Du=Q$ with the prescribed trace. Equality in the conjugate inequality proves minimality and forces this gradient for any minimizer. Boundedness of the flux permits differentiation and testing by density, so the weak equation is equivalent to minimality. The trace gives uniqueness. The graph is Lipschitz exactly when $V(r)=V(1)$ for some $r<1$, by uniqueness of the maximizing flux.

\volsub{One trace and all traces}
For the annulus on \refpage{annulus}, the greatest admissible height difference is $\operatorname{arcosh}2$. The limiting radial slope $1/\sqrt{r^2-1}$ is integrable. Larger differences $m$ give $V'_-(1)=2\pi(m-\operatorname{arcosh}2)$ by \companion{579}{Chapter~31, Theorem~2}. For \emph{every} continuous datum to admit a classical minimal graph continuous up to the boundary of a bounded $C^2$ domain in dimension $n\ge2$, the precise condition is nonnegative boundary mean curvature, positive on spheres. See \companion{577}{Chapter~31, p.~577} and the references on \refpage{annulus}.

\paperpart{contours}{10.10}{A disk or an annulus bounded by curves}
In \route{area}{Section~10.9} the base is fixed. Here the conformal type of the surface may vary. By Douglas--Radó a Jordan curve in $\R^3$ bounding a continuous disk of finite Lebesgue area with homeomorphic boundary map spans a conformal harmonic disk of least area. This includes every rectifiable Jordan curve, by taking a cone. We allow branch points.

Prescribe two disjoint such curves. Take continuous weakly monotone traversals $f,g$ of degree one in the chosen orientations with finite $H^{1/2}$ seminorm. For unoriented curves try both relative orientations. Let $C_l(f,g)$ be the harmonic extension energy $\tfrac12\int|DX|^2$ on the cylinder of circumference $2\pi$ and length $l>0$. Write $\sigma(f)^2$ for the mean squared distance of $f$ from its mean. Put
\[
 C(\eps)=\inf_{l,f,g}
 \big[C_l(f,g)+\eps\big(l+l^{-1}+\sigma(f)^{-2}+\sigma(g)^{-2}\big)\big].
\]
The minimum at zero in this Douglas class is attained precisely when
\[
             \lim_{\eps\downarrow0}\frac{C(\eps)-C(0)}{\eps}<\infty .
\]
This covers equality with the sum of the two disk levels, where a long cylinder can approach the same energy. See \companion{582}{Chapter~31, Theorem~4}.

\stephead{Proof}
The limit exists by concavity, allowing infinity. An attaining triple gives an upper bound by its penalty. Conversely choose triples within $\eps^2$ of the penalized infimum. If the limit is finite, their penalties stay bounded. Thus $l$ stays away from zero and infinity, and neither variance can vanish in the limit.

After extraction the lengths converge. In mode $j\ne0$, harmonic interpolation uses the two coefficients $\sinh(|j|(l-t))/\sinh(|j|l)$ and $\sinh(|j|t)/\sinh(|j|l)$. Integration by parts gives a matrix with diagonal $\coth(|j|l)$ and off-diagonal $-1/\sinh(|j|l)$, multiplied by $\pi|j|$. Its smaller eigenvalue before multiplication is $\tanh(|j|l/2)$. This bounds both $H^{1/2}$ seminorms uniformly.

Normalize the nondecreasing lifts of the two parametrizations modulo $2\pi$. Helly selection gives almost everywhere convergence, hence $L^2$ convergence of the bounded curve values. The limits have finite seminorm by Fatou. A jump of size strictly between zero and $2\pi$ in a lift gives distinct one-sided curve values. The seminorm across that jump would dominate a positive multiple of $\int_0^b\int_0^b(s+t)^{-2}\,ds\,dt=\infty$. A full turn in one jump would give zero variance. Hence both limits are admissible, and Fatou on the nonnegative mode energies gives attainment.

\volsub{Why two disks enter the comparison}
For fixed traces let $l\to\infty$. The constant mode interpolates affinely, so its energy tends to zero. The nonconstant mode matrices, divided by $\pi|j|$, tend to the identity and are uniformly bounded for $l\ge1$. Summability of the two trace seminorms therefore gives convergence to the sum of the two harmonic disk energies. Taking infima shows $C(0)$ is at most the sum of the two disk levels. Under strict inequality Douglas' criterion gives attainment. At equality the penalty test detects whether an attaining annulus exists alongside this degenerating sequence. Branch points are allowed and the argument gives no assertion of embeddedness.

\paperpart{curvature}{10.11}{Prescribed positive Gaussian curvature}
Let $K>0$. On a bounded connected smooth plane domain, possibly with holes, prescribe smooth boundary values $g$. A graph with positive Hessian must solve
\[
             \det D^2u=K(1+|Du|^2)^2,\qquad u|_{\partial\Om}=g .
\]
There is a smooth solution up to the boundary precisely when $g$ has a smooth extension $v$ with
\[
            D^2v>0,\qquad \det D^2v>K(1+|Dv|^2)^2
                  \quad\text{on }\overline\Om .
\]
Sufficiency is the strict subsolution theorem of \href{https://www.math.jhu.edu/~js/msri.notes.pdf}{Spruck, Lecture~4, Theorem~4.5}. For necessity linearize $\sqrt{\det D^2u}-\sqrt K(1+|Du|^2)$ at a solution. The linearized operator $L$ is uniformly elliptic on the closure and has no zero order term. Solve $L\phi=1$ with zero values. Then $u+t\phi$ works for small $t>0$. Linearization along the segment between two solutions gives uniqueness by the maximum principle. Reflect $g$ for a negative Hessian. See \companion{603}{Chapter~32, Theorem~1} for the equivalent test by measures.

\volsub{A prescribed space curve}
For a smooth embedded boundary marking $\gamma$ on a compact connected orientable surface $M$, let $\nu:M\to S^2$ be smooth of full rank and normal to the boundary tangent. In the metric $\sigma=\nu^*g_{S^2}$ put
\[
        X=f\nu+d\nu(\nabla f),\qquad A=\nabla^2 f+f\sigma .
\]
Differentiation gives $dX=d\nu\circ A^\sharp$. The normal contribution from differentiating the second term cancels $df\,\nu$. Thus a locally strictly convex immersion of curvature $K$ with this normal is equivalent to
\[
 A>0,\qquad\det_\sigma A=1/K,\qquad
 f=\gamma\cdot\nu,\quad df=\gamma\cdot d\nu\quad\text{on }\partial M ,
\]
where the two boundary equalities specify the whole first jet. Conversely take $f=X\cdot\nu$ and differentiate to recover the formula for $X$.

\companion{612}{Chapter~32, Theorem~10} tests this system by finite sets of inequalities. The key identity is $\sqrt{\det A}=\inf_{T>0,\ \det T=1}\operatorname{tr}(TA)/2$ for positive $A$ in an orthonormal frame. It follows by the arithmetic-geometric mean inequality with equality at $T=\sqrt{\det A}\,A^{-1}$. A lower bound uses every test. An upper bound needs only one suitably chosen test. At stage $l$ impose both boundary equalities at the first $l$ boundary points of a dense list. At the first $l$ interior points use the first $l$ lower tests of a dense list at level $1/\sqrt K$, and one upper test per point with tolerance $1/l$. A common bound on the $C^5$ norms of the normals, their inverse differentials, the $H^q$ norms of $f$ for fixed integer $q>6$ and the selected matrices permits passage to the limit. The limit satisfies the determinant equation by density and compactness. The chapter proves smoothness and gives the equivalent test on the data alone. Embeddedness requires additional secant inequalities. For two coaxial circular ends \companion{607}{Theorem~7} counts the images, including profiles that turn past a boundary circle.

\paperpart{guide}{11}{Results and proofs}
Chapter numbers refer to \companion{2}{\emph{the complete edition}}. Sections~1--5 of this paper prove the minimum criterion. For a minimum in the original class see \route{direct}{Sections~10.1--10.4}. For a weak equation see \route{natural}{Sections~10.5--10.8}.

\volsub{Which minimum is sought?}
Start with the \route{setting}{admissible class}. The \route{records}{boundary observation} retains the law, the \route{selection}{selection estimate} controls interior variations, and the \route{comparison}{comparison coordinate} transfers the estimates to every representative. The finite-integral theorem is \companion{59}{Chapter~2, Theorem~26} (p.~59). For individually bounded jets see \companion{54}{Theorem~20} (p.~54), for the original depth scale \companion{61}{Theorem~27} (p.~61), and for the imposed law \companion{78}{Theorem~34} (p.~78). 

For an ordinary minimum with $Bu=g$, \route{direct}{the direct method} requires closure under the chosen convergence. For convexity in the gradient alone see \route{gradient}{the compactness test}, \companion{140}{Chapter~5, Theorem~7} (p.~140). The \route{stronglimit}{identification of minimizers} uses stronger growth and convexity assumptions. \companion{87}{Chapters~3--4} treat traces and finite variations. Chapters~6--10 examine how graph observations, cuts and concentration affect recovery. Chapters~11--15 give examples with singular fields and stresses.

\volsub{Comparison and attainment}
\companion{15}{Chapter~1, Theorem~3} keeps the first and second variations in a compact space of observations. \companion{64}{Chapter~2, Section~22} compares this construction with the sequential one. For the \route{stronger}{three conclusions of the classification} see \companion{50}{Chapter~2, Theorem~18} (p.~50). If the class is changed by allowing nonsmooth fields, one has to compare the two infima. \companion{618}{Appendix~A} treats that gap. \companion{829}{Appendix~B} gives a regular example without a finite state.

\volsub{A derivative on the boundary}
First distinguish an \route{imposed}{imposed law from a boundary energy}. The derivative of the boundary energy enters the weak equation. For an imposed law, \route{exacttrace}{Section~10.6} tests whether the limiting field retains the derivative. See Chapter~2, \companion{66}{Theorems~29} and~\companion{73}{32} (pp.~66 and~73). Chapter~16 treats an imposed law in \companion{363}{Theorems~5--7} and \companion{370}{Corollary~8} (pp.~363--370). Two analytic laws have the same harmonic solution $x_1$ and the same zero infimum. For one law the least $L^2$ discrepancy of a constant $|c|\le M$ is proportional to $e^{-M^2}$, for the other to $(1+M^2)^{-1}$. Only the first admits an order minimum. The chapter then determines the gradient bound, the \route{cost}{second derivative costs} and the \route{profile}{fourth-order equation}.

For \route{equation}{$A u_N+B u_\tau+cu=f$} see the Fredholm test in \companion{398}{Chapter~17, Theorem~17} (p.~398). Solvability requires the range conditions even at index zero. \companion{400}{Corollary~18} treats the Dirichlet spectrum. Chapters~18--23 derive boundary gradient estimates. Chapters~24--30 treat loss of continuity and compactness for large slopes. See \route{nonlinear}{Section~10.8} for the different conclusions between barriers.

\volsub{A curve or a ring}
For \route{area}{least area}, Chapter~31 distinguishes attainment for one trace (\companion{576}{Theorem~1, p.~576}) from solvability for all continuous data. The \route{annulus}{annulus example} gives one explicit failure of classical solvability with smooth values (\companion{577}{pp.~577--578}). For \route{contours}{two contours}, \companion{582}{Theorem~4} (p.~582) tests whether the infimum is attained by an annulus, including the case of equality with the sum of the two disk levels. For \route{curvature}{prescribed positive Gaussian curvature}, \companion{602}{Chapter~32} treats the graph with prescribed Hessian sign, the turning profiles between circular ends and the more general problem of filling a fixed boundary. A parametric annulus can turn past its boundary circle. A graph over a fixed ring cannot.

\paperpart{verified}{12}{Scope of the proof}
\smallskip
The theorems \file{finite_integral_criterion} and \file{bounded_jet_criterion} assume a nonempty class stable under interior variations. Lean constructs the unit normal and a common collar from local defining functions. In \file{stable_classification} the lift over a prescribed geometric minimum and the weighted estimate at some minimum are separate conclusions. These statements concern the sequences on \refpage{setting}. They do not assert that a single limit field has the prescribed derivatives.

For the \route{imposed}{continuous oblique law}, \file{oblique_criterion} in \file{ObliqueMinimum} also proves nonemptiness. For the \route{data}{data in Section~6.1}, see \file{continuous_value_solution}, \file{lipschitz_data}, \file{piecewise_criterion}, \file{array_criterion} and \file{mixed_criterion}. The mixed result requires a compatible jet. The formal proofs sometimes use different constructions. In particular, \file{DiskFailure} proves the obstruction on \refpage{scale} with the explicit load $4$ and zero value and normal derivative.

On the disk, \file{LawGraphSeven} proves attainment, the interior equation, both sharp cost ratios and the rescaled gradient limits under the stated boundary inequality. The file \file{LawGraphEight} gives a minimizing solution with the weak second boundary condition. The classical boundary formulas require smoothness. The proof of the \route{annulus}{annulus proposition} in \file{AnnulusCounterexample} starts with the Cartesian equation. It uses no general existence or nonexistence theorem for minimal graphs. The lemma \file{Graph.jump} bounds the rise from the outer trace to the inner point $(1,0)$. The theorem \file{counterexample} joins the height estimate to the two endpoint assertions.

\volsub{Limits of the formal verification}
The radial family following the annulus proof and the simultaneous families in the two height coordinates, including the endpoints, are given here as written arguments. For prescribed values see \route{direct}{Sections~10.1--10.4}. The higher-order trace example and the classical trace interpretation of the joint closure use written arguments. For the mixed problem \file{domain_mixed} uses a smooth interface and the stated bulk and surface bounds. For the \route{exacttrace}{normal derivative test} see \file{QuantPrescribed} and \file{QuantSmooth}. A pointwise law from the weak flux requires a further trace hypothesis. For the linear oblique problem Lean checks the index calculation on circles. Passage to general domains and continuous Dirichlet data is on paper. The nonlinear existence proofs with barriers and the geometric results for area and curvature are partly formalized. The \companion{874}{verification summary in the complete edition} links to the scope in each of the 32 chapters, including the precise inputs to these results.

\volsub{References}
\begingroup\small\setlength{\parindent}{0pt}\setlength{\parskip}{3pt}
D. Hilbert, \href{https://upload.wikimedia.org/wikipedia/commons/6/6d/Hilbert_-_Mathematische_Probleme.pdf\#page=38}{Mathematische Probleme}, \emph{Nachr. Ges. Wiss. Göttingen, Math.-Phys. Kl.} (1900), 253--297. English translation by M. W. Newson, \href{https://www.mat.uc.pt/~delfos/hilbertprob.pdf\#page=22}{Mathematical problems}, \emph{Bull. Amer. Math. Soc.} \textbf{8} (1902), 437--479.

I. Ekeland, \href{https://doi.org/10.1016/0022-247X(74)90025-0}{On the variational principle}, \emph{J. Math. Anal. Appl.} \textbf{47} (1974), 324--353.

O. A. Ladyzhenskaya and N. N. Uraltseva, \emph{Linear and Quasilinear Elliptic Equations}, Academic Press, 1968.

H. Jenkins and J. Serrin, \href{https://doi.org/10.1515/crll.1968.229.170}{The Dirichlet problem for the minimal surface equation in higher dimensions}, \emph{J. Reine Angew. Math.} \textbf{229} (1968), 170--187. J. Serrin, \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1970.2/ICM1970.2.ocr.pdf\#page=875}{Boundary curvatures and the solvability of Dirichlet's problem}, \emph{Actes du Congrès International des Mathématiciens} (Nice, 1970), vol.~2, 867--875.

A. Henriksson, \href{https://doi.org/10.5281/zenodo.25312429}{Boundary values, stationary graphs and escape on the disk}, 17 December 2026, and \href{https://doi.org/10.5281/zenodo.25753482}{The Lavrentiev gap and weak solutions in Hilbert's twentieth problem}, 29 December 2026. See also Appendix~A of the complete edition.
\endgroup
\noteend
\clearpage
\phantomsection\label{p2m}
\pdfbookmark[0]{Appendix. Prove2Me verification records}{p2m-records}
\newcommand{\proofscope}{\route{verified}{Section~12}}
\voltitle{Appendix\quad Prove2Me verification records}
\noindent Prove2Me verified the Lean proofs of the ten statements listed below. Each title links to the formal statement and its proof. For the scope of the formalization, see \proofscope.\par
\begingroup
\newcommand{\proofrecord}[4]{%
\par\noindent\href{#1}{\textbf{#2}}\par\nobreak
\noindent{\color{soft}\fontsize{9.5}{12}\selectfont\texttt{\detokenize{#3}}\hfill\texttt{#4}}\par\vskip 6.5pt}
\volsub{Generalized minima and first variations}
\proofrecord{https://prove2.me/theorems/9d05b276-02bf-5909-a221-011fede7b7fb}{Finite generalized minima with prescribed boundary data}{HilbertXX.finite_integral_criterion}{HilbertXX.lean}
\proofrecord{https://prove2.me/theorems/88b70992-1135-5bc6-b469-992ef80cab50}{Bounded jets and the global weighted estimate}{HilbertXX.bounded_jet_criterion}{VariationalExistence.lean}
\proofrecord{https://prove2.me/theorems/380964b5-fa5d-57e9-8ece-c6b8ad68730d}{Stationary lifts of prescribed geometric minima}{HilbertXX.stable_classification}{StableLocal.lean}
\proofrecord{https://prove2.me/theorems/18555b00-d249-55c7-94f4-d89f4bfc3bdb}{Lifting prescribed minima and controlling weighted descent}{HilbertXX.stationary_lifting}{Stationary.lean}
\proofrecord{https://prove2.me/theorems/6342f249-2374-52e6-9f16-a8b39dc2dbd0}{A continuous outward normal and a uniform inward depth}{HilbertXX.outward_normal}{NormalGeometry.lean}
\volsub{Boundary data and descent on the disk}
\proofrecord{https://prove2.me/theorems/d0ab4ca1-fd9e-597f-9736-e5e5c988f9d8}{Vanishing energy and recovery of a unit normal derivative}{HilbertXX.disk_boundary_layer}{Layer.lean}
\proofrecord{https://prove2.me/theorems/1be32f1e-b830-5f26-995f-7bf08a7229b2}{A fixed test excluding stationary sequences}{HilbertXX.disk_no_stationary_sequence}{Obstruction.lean}
\proofrecord{https://prove2.me/theorems/19b4d7d6-a032-5ff9-847c-496ee311fe7a}{Unbounded descent under a fixed load}{HilbertXX.disk_unbounded_descent}{Obstruction.lean}
\volsub{Minimal graphs on an annulus}
\proofrecord{https://prove2.me/theorems/d1396e75-360f-542c-a170-2b5c55b8a81d}{A height bound without solvability at the endpoint}{HilbertXX.annulus_counterexample}{AnnulusCounterexample.lean}
\proofrecord{https://prove2.me/theorems/2d72b6ab-1522-5414-9e01-f4729bf76a6d}{A boundary jump bound for minimal graphs}{HilbertXX.annulus_jump}{AnnulusGap.lean}
\endgroup
\medskip
{\color{rulegray}\hrule height .4pt}\smallskip
\begingroup\small
\noindent\textbf{\color{ink}Main Lean.} \href{https://zenodo.org/records/25989328}{\texttt{Lean/Main}} contains the ten proofs accepted by Prove2Me and their shared definitions for Lean 4.33.1.\par
\smallskip
\noindent\textbf{\color{ink}\texttt{Lean/Outdated}} contains the earlier Lean 4.37.1 projects retained for reference. The file names on the right refer to these modules.\par
\endgroup
\end{document}